\PassOptionsToPackage{unicode}{hyperref}
\PassOptionsToPackage{hyphens}{url}
\documentclass[
  11pt,
]{article}
\usepackage{amsmath,amssymb}
\usepackage{iftex}
\ifPDFTeX
  \usepackage[T1]{fontenc}
  \usepackage[utf8]{inputenc}
  \usepackage{textcomp} 
\else 
  \usepackage{unicode-math} 
  \defaultfontfeatures{Scale=MatchLowercase}
  \defaultfontfeatures[\rmfamily]{Ligatures=TeX,Scale=1}
\fi
\usepackage{lmodern}
\ifPDFTeX\else
\fi
\IfFileExists{upquote.sty}{\usepackage{upquote}}{}
\IfFileExists{microtype.sty}{
  \usepackage[]{microtype}
  \UseMicrotypeSet[protrusion]{basicmath} 
}{}
\makeatletter
\@ifundefined{KOMAClassName}{
  \IfFileExists{parskip.sty}{%
    \usepackage{parskip}
  }{
    \setlength{\parindent}{0pt}
    \setlength{\parskip}{6pt plus 2pt minus 1pt}}
}{
  \KOMAoptions{parskip=half}}
\makeatother
\usepackage{xcolor}
\usepackage[margin=1in]{geometry}
\usepackage{longtable,booktabs,array}
\usepackage{calc} 
\usepackage{etoolbox}
\makeatletter
\patchcmd\longtable{\par}{\if@noskipsec\mbox{}\fi\par}{}{}
\makeatother
\IfFileExists{footnotehyper.sty}{\usepackage{footnotehyper}}{\usepackage{footnote}}
\makesavenoteenv{longtable}
\providecommand{\tightlist}{%
  \setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}
\ifLuaTeX
  \usepackage{selnolig}  
\fi
\IfFileExists{bookmark.sty}{\usepackage{bookmark}}{\usepackage{hyperref}}
\IfFileExists{xurl.sty}{\usepackage{xurl}}{} 
\hypersetup{
  pdftitle={The linearised realizability operator at the round odd sphere is Branson's intertwiner: Cotton--York duality, \textbackslash zeta\_\{TT\}\^{}\{(n)\}(0) = \textbackslash dim SO(n+1, 1), exact functional determinants, and spin-2/spin-0 trace duality},
  pdfauthor={Jay Thrussell},
  hidelinks,
  pdfcreator={LaTeX via pandoc}}

\title{The linearised realizability operator at the round odd sphere is
Branson's intertwiner: Cotton--York duality,
\(\zeta_{TT}^{(n)}(0) = \dim SO(n+1, 1)\), exact functional
determinants, and spin-2/spin-0 trace duality}
\author{Jay Thrussell\thanks{Independent researcher. Correspondence: jaythrussell@gmail.com.}}
\date{December 2026}

\begin{document}
\maketitle
\begin{abstract}
Let \((S^n, \gamma)\) be the unit round sphere of odd dimension
\(n = 2m + 1 \ge 3\), and let
\(F^{(n)}(g) = \operatorname{Cod}_g(\tilde K^{(n)}(g))\) be the
third-order Riemannian realizability operator defined on
\(\{\det\mathbb M^{(n)} > 0\}\) by the degree-\(m\) Lovelock adjugate
\(\mathbb M^{(n)}\) and
\(\tilde K^{(n)} = (\det\mathbb M^{(n)})^{1/(n-1)}(\mathbb M^{(n)})^{-1}\)
(for \(n = 3\), \(\mathbb M^{(3)} = -G\), the negative Einstein tensor).
We establish five theorems governing the spectral geometry of
\(DF^{(n)}_\gamma\) and the transverse-traceless (\(TT\)) second
variation of total absolute curvature
\(J(g) = \int_{S^3}\sqrt{\det(-G)}\,dV_g\).

First, on \((S^3, \gamma)\), we give a standalone proof that
\(DF_\gamma = DC_\gamma\) pointwise on all of
\(\operatorname{Sym}^2 T^*S^3\) (where
\(C(g) = \operatorname{Cod}_g(\operatorname{Ric}_g - \tfrac{1}{4}R_g g)\)
is the three-dimensional Cotton tensor). Hodge dualisation yields
\(2{\star}DF_\gamma = 2DY_\gamma : \operatorname{Sym}^2_0[0] \to TT[3]\),
which restricts on \(TT(S^3)\) to
\(\operatorname{curl}_\gamma\circ(-\Delta_\gamma + 2)\) with chiral
eigenvalues \(\pm n(n^2 - 1)\) on the \(SO(4)\) summands
\((j, j+2)\oplus(j+2, j)\) of dimension \(n^2 - 4\) each
(\(n = 2j + 3 \ge 3\), the \(s = 2\) case of the helicity-\(s\) count
\(n^2 - s^2\) per chirality), transforms with Möbius conformal weights
\(0 \to 3\) as Branson's third-order spin-2 intertwiner, and closes the
exact conformal BGG deformation sequence
\(0 \to \mathfrak{so}(4,1) \to \mathfrak X(S^3) \xrightarrow{\mathcal K} \operatorname{Sym}^2_0 \xrightarrow{2{\star}DF_\gamma} TT \to 0\).

Second, we prove \(\zeta_{TT}(0) = 10 = \dim\mathfrak{so}(4,1)\) by two
independent routes: direct Hurwitz continuation across the entire
even-power multiplier class
\(\lambda_n = c\,n^p(1 + \sum_{k\ge 1}a_k n^{-2k})\) --- together with
explicit odd-power counterexamples shifting the count to
\(10 + 8a/3 - 2a^3/9\) and \(10 - 2a/3\) --- and a conceptual
Gilkey--Lichnerowicz proof yielding the complete Hodge--York sector
table (\(\operatorname{Sym}^2_0 : 0\), exact
\(\operatorname{im}\mathcal K : -5\), coexact
\(\operatorname{im}\mathcal K : -5\), \(TT : +10\), Obata scalar shape
modes \(n \ge 3 : -5\)).

Third, we prove a general cancellation theorem on odd-dimensional
spheres: for any even polynomial multiplicity \(d(N)\) and commuting
positive multipliers in even powers of \(1/N\), the Kontsevich--Vishik
multiplicative anomaly vanishes identically
(\(\ln\det_\zeta(AB) = \ln\det_\zeta A + \ln\det_\zeta B\)), and every
symmetric factor pair \((N^2 - a^2)\) cancels all odd powers of \(m\) in
\(d(m - a) + d(m + a)\), eliminating Glaisher--Kinkelin constants.
Unifying \(DF_\gamma^* DF_\gamma|_{TT} = \tfrac{1}{2}P_3^2\) and the
\(TT\) Hessian \(\mathcal Q_{TT} = -\tfrac{1}{16}P_1 P_3\) of \(J\)
(\(P_1 = B = \sqrt{-\Delta_\gamma + 1}\), \(P_3 = B(B^2 - 1)\)), we
derive exact elementary closed forms in \(\zeta(3)/\pi^2\), \(\ln 2\),
\(\ln 3\), and \(\ln\pi\) for \(\ln\det_\zeta(P_1|_{TT})\),
\(\ln\det_\zeta(P_3|_{TT})\),
\(\ln\det_\zeta(\tfrac{1}{2}P_3^2|_{TT})\),
\(\ln\det_\zeta(\tfrac{1}{16}P_1P_3|_{TT})\), and the scalar Jacobi
operator \((B^2 - 4)|_{\mathrm{scal}, n\ge 3}\).

Fourth, on York's splitting
\(\operatorname{Sym}^2 T^*S^3 = TT \oplus \operatorname{im}\mathcal K \oplus C^\infty\gamma\),
linearised scalar curvature \(\delta R\) and \(DF_\gamma\) act on
complementary gauge-invariant sectors;
\(\zeta_{TT}(0) + 2\zeta_{\mathrm{scal}, n\ge 3}(0) = 0\) and
\(\operatorname{Tr}_\zeta(\mathcal Q_{TT}) = 0\); and at \emph{every}
harmonic shell \(n \ge 1\) the spin-2 and spin-0 traces satisfy the
exact multiplicity--eigenvalue swap
\(\operatorname{Tr}_{TT, n}(\mathcal Q_{TT}) = -\tfrac{1}{8}\operatorname{Tr}_{\mathrm{scal}, n}((B^2 - 1)(B^2 - 4)) = -\tfrac{1}{8}n^2(n^2 - 1)(n^2 - 4)\),
together with a four-way shell identity of common value \(n(n^2 - 4)\)
and closed-form partial sum
\(\tfrac{1}{4}(N - 2)(N - 1)(N + 2)(N + 3)\).

Fifth, answering the linearisation question of {[}MA, Open Problem 5{]}
at every round odd sphere \(S^{2m+1}\) (\(n = 2m + 1 \ge 3\)), we prove
\(\delta\mathbb M^{(n)} = \tfrac{1}{n-2}\delta(-G)\),
\(DF^{(n)}_\gamma = DC_\gamma\) identically on
\(\operatorname{Sym}^2 T^*S^n\), exact \(TT\) singular values
\(\lambda_N^2 = \frac{1}{2(n-2)^2}(N^2 - (\frac{n-3}{2})^2)(N^2 - (\frac{n-1}{2})^2)^2\),
universal mode count
\(\zeta_{TT}^{(n)}(0) = \binom{n+2}{2} = \dim SO(n+1, 1)\)
(\(10, 21, 36, 55, 78\) for \(n = 3, 5, 7, 9, 11\)), the exact
closed-form \(S^5\) determinant
\(\ln\det_\zeta(DF^{(5)*}_\gamma DF^{(5)}_\gamma|_{TT}) = -\frac{27\zeta(5)}{8\pi^4} + \frac{81\zeta(3)}{8\pi^2} + 9\ln 2 - 15\ln 3 - 36\ln\pi\),
and three structural obstructions showing why \(n = 3\) is unique.
\end{abstract}

\emph{This is a companion of {[}MA{]} and {[}MB{]}, which establish the
intrinsic realizability operator \(F(g) = \mathrm{Cod}_g(\tilde K(g))\)
and the global theory of three-dimensional hypersurfaces in Euclidean
four-space \(E^4\). Here the linearised operator at the round odd
spheres is identified with the linearised Cotton operator and Branson's
intertwiner, and its spectral invariants are computed exactly.}

\emph{The companion papers {[}MA{]} and {[}MB{]} are deposited at
Zenodo, DOIs
\href{https://doi.org/10.5281/zenodo.23765514}{10.5281/zenodo.23765514}
and
\href{https://doi.org/10.5281/zenodo.23805266}{10.5281/zenodo.23805266};
the author's earlier archive is under concept DOI
\href{https://doi.org/10.5281/zenodo.21264118}{10.5281/zenodo.21264118}.
The twelve verification scripts for this paper, together with their run
log, are deposited with this paper at Zenodo under concept DOI
\href{https://doi.org/10.5281/zenodo.25017114}{10.5281/zenodo.25017114}.
Appendix V indexes every displayed result against the script that
reproduces it, and discloses the use of large-language-model systems.}

\hypertarget{introduction}{%
\subsection{1. Introduction}\label{introduction}}

At the unit round three-sphere \((S^3, \gamma) \subset E^4\), two
intrinsic differential operators arise naturally from hypersurface
geometry in Euclidean four-space:

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{The linearised realizability operator \(DF_\gamma\).} On the
  open cone \(\mathcal U(\Sigma) = \{g : \det(-G_g) > 0\}\) of a
  three-manifold \(\Sigma^3\), the algebraic shape proxy
  \(\tilde K(g) := \sqrt{\det M}\,M^{-1}\) (\(M := -g^{-1}G_g\))
  satisfies the Gauss equation identically, and a metric
  \(g \in \mathcal U(\Sigma)\) admits a local smooth isometric immersion
  in \(E^4\) if and only if
  \(F(g) := \operatorname{Cod}_g(\tilde K(g)) = 0\) ({[}MA, Theorem
  A{]}). At the unit round metric \(\gamma\), where
  \(\tilde K(\gamma) = \gamma\) and \(F(\gamma) = 0\), the Fréchet
  derivative
  \(DF_\gamma : \operatorname{Sym}^2 T^*S^3 \to \Omega^2(S^3; T^*S^3)\)
  governs infinitesimal isometric deformations of \(S^3 \subset E^4\).
\item
  \textbf{The transverse-traceless Hessian of total absolute curvature
  \(J\).} For \(g \in \mathcal U(\Sigma)\), the intrinsic total absolute
  curvature functional \(J(g) := \int_\Sigma \sqrt{\det(-G_g)}\,dV_g\)
  is stationary at every realizable metric ({[}MB, Proposition 5.10 and
  Theorem 5.19{]}). At \((S^3, \gamma)\), its quadratic second variation
  on transverse-traceless perturbations \(h \in TT(S^3)\) is given by
  {[}MB, Theorem 5.5{]}:
  \[Q(h) := \frac{1}{2} D^2 J_\gamma(h, h) = \langle h,\, \mathcal Q_{TT} h\rangle_{L^2(S^3)}, \qquad \mathcal Q_{TT} = -\frac{1}{16}(-\Delta_\gamma + 2)(-\Delta_\gamma + 3),\]
  where \(\Delta_\gamma = \operatorname{tr}_\gamma\nabla^2 \le 0\) is
  the rough Laplacian on symmetric \(2\)-tensors (eigenvalue
  \(-(n^2 - 3)\) at \(TT\) harmonic shell \(n \ge 3\)).
\end{enumerate}

Both operators turn out to be built from the same two conformally
covariant operators of Branson (1995) and Beckner (1993) on
\((S^3, \gamma)\): \[P_1 = B, \qquad P_3 = B(B^2 - 1),\] where \(B\)
acts as \(n\) on the \(n\)-th harmonic shell: on scalar spherical
harmonics \(\mathcal H_\ell(S^3)\) (\(n := \ell + 1 \ge 1\)),
\(-\Delta_\gamma = n^2 - 1\) and \(B := \sqrt{-\Delta_\gamma + 1}\); on
\(TT\) eigenmodes at shell \(n \ge 3\) the Lichnerowicz--rough shift
gives \(-\Delta_\gamma = n^2 - 3\), \(-\Delta_\gamma + 2 = n^2 - 1\),
and \(B := |\operatorname{curl}_\gamma| = \sqrt{-\Delta_\gamma + 3}\).
On \(TT(S^3)\), the self-adjoint normal operator
\(DF_\gamma^* DF_\gamma|_{TT}\) equals \(\tfrac{1}{2}P_3^2\), while
\(\mathcal Q_{TT} = -\tfrac{1}{16}P_1 P_3\) --- placing extrinsic
\(E^4\) realizability and the second variation of total absolute
curvature inside three-dimensional conformal spectral geometry.

\hypertarget{standing-background-from-companions}{%
\subsubsection{1.1 Standing background from
companions}\label{standing-background-from-companions}}

We build directly on the published companion papers without re-proving
their theorems:

\begin{itemize}
\tightlist
\item
  \textbf{{[}MA{]}} (Thrussell 2026a, doi:10.5281/zenodo.23765514):
  defines \(\mathcal U(\Sigma)\), \(\tilde K\), and
  \(F(g) = \operatorname{Cod}_g(\tilde K)\); proves \textbf{{[}MA,
  Theorem E{]}}
  (\(\ker DF_\gamma = \{2u\gamma\} + \{\mathcal L_X\gamma\}\)
  intersecting on the \(4\)-dimensional first-harmonic space,
  \(DF_\gamma|_{TT} = \operatorname{Cod}_\gamma\circ\tfrac{1}{2}(-\Delta_\gamma + 2)\),
  \(\|\operatorname{Cod}_\gamma h\|^2 = 2\|\nabla h\|^2 + 6\|h\|^2\),
  \(\|DF_\gamma h\|^2 = \tfrac{1}{2}\langle h, (-\Delta_\gamma + 3)(-\Delta_\gamma + 2)^2 h\rangle\),
  and closed complemented range on \(C^{k,\alpha}\)); records a
  compressed summary of the Cotton--York identification and
  \(\zeta_{TT}(0) = 10\) in \textbf{{[}MA, Remark 6.1{]}}; proves
  \textbf{{[}MA, Proposition 6.2{]}}
  (\(\delta R(2u\gamma) = -4(\Delta_\gamma + 3)u\)); proves
  \textbf{{[}MA, Theorem 8.6{]}} (nonlinear dualisation
  \(W^{cd} = \tfrac{1}{2}\epsilon^{cab}\mathcal R_{ab}{}^d\) spanning
  Rivertz's six polynomials); and formulates the odd-dimensional
  realizability operator
  \(F^{(n)}(g) = \operatorname{Cod}_g(\tilde K^{(n)})\) in
  \textbf{{[}MA, §12 \& Open Problem 5{]}}.
\item
  \textbf{{[}MB{]}} (Thrussell 2026b, doi:10.5281/zenodo.23805266):
  proves \textbf{{[}MB, Theorem 5.5{]}} giving
  \(Q(h) = \langle h, \mathcal Q_{TT} h\rangle_{L^2}\) with eigenvalue
  \(-\tfrac{1}{16}n^2(n^2 - 1)\) at shell \(n \ge 3\) on \(TT(S^3)\).
\item
  \textbf{{[}M3{]}} (Thrussell 2026, doi:10.5281/zenodo.25017112):
  computes the complete four-rung \(TT\) second-variation ladder
  \(\lambda_0, \lambda_1, \lambda_2, \lambda_3\) of the surface
  quermassintegrals \((W_0, W_1, W_2, W_3)\) at \((S^3, \gamma)\),
  proving that both Alexandrov--Fenchel deficits share the \(TT\)
  Hessian \(\tfrac{3}{4}(n^2 - 1)^2\) and that the four rungs and AF
  deficit carry \(\zeta\)-regularised traces \([-5, -9, -4, 0]\) and
  \(+3\) ({[}M3, Theorem 5.2{]}).
\item
  \textbf{{[}M8{]}} (Thrussell 2026, doi:10.5281/zenodo.25017122):
  proves the nonlinear Banach chart of realizable metrics near
  \((S^3, \gamma)\) and near every convex realizable metric ({[}MA, Open
  Problem 1{]}).
\item
  \textbf{{[}M10{]}} (Thrussell 2026, doi:10.5281/zenodo.25017126):
  proves that on \(\{\det(-G) > 0\}\), nonnegative scalar curvature
  \(R \ge 0\) forces the first Newton tensor
  \(T_1 = (\operatorname{tr}\tilde K)g - \tilde K\) to be strictly
  definite everywhere, giving nonlinear \(TT\)-ellipticity of \(DF_g\)'s
  symbol.
\end{itemize}

\hypertarget{prior-art-and-what-is-new-in-this-paper}{%
\subsubsection{1.2 Prior art and what is new in this
paper}\label{prior-art-and-what-is-new-in-this-paper}}

The conformal operators and sequences appearing in §§2--3 have
distinguished classical origins that we credit explicitly throughout:

\begin{itemize}
\tightlist
\item
  \textbf{Branson (1995)} and \textbf{Beckner (1993)} classified
  conformally covariant differential and pseudodifferential intertwiners
  on round spheres, including scalar \(P_1, P_3\) and the spin-2
  third-order Cotton--York intertwiner
  \(2DY_\gamma : \operatorname{Sym}^2_0[0] \to TT[3]\) with eigenvalues
  \(\pm n(n^2 - 1)\).
\item
  \textbf{Gasqui and Goldschmidt (1984)} and \textbf{Čap, Slovák and
  Souček (2001)} established exactness of the three-dimensional
  conformal deformation (Bernstein--Gelfand--Gelfand) sequence
  \(0 \to \mathfrak{so}(4,1) \to \mathfrak X(S^3) \xrightarrow{\mathcal K} \operatorname{Sym}^2_0 \xrightarrow{2DY_\gamma} TT \to 0\).
\item
  \textbf{Gilkey (1995)}, \textbf{Lichnerowicz (1961)}, and
  \textbf{Obata (1962)} established odd-dimensional heat-coefficient
  vanishing \(a_{n/2} = 0\), the Einstein intertwining
  \(\Delta_L\mathcal L_\xi g = \mathcal L_{\Delta_H\xi}g\), and the
  trace-free Hessian kernel on round spheres.
\item
  \textbf{Lovelock (1971)} classified the divergence-free curvature
  tensors \(\mathbb M^{(n)}\) in arbitrary dimension, \textbf{Rubin and
  Ordóñez (1984)} computed the explicit \(TT\) spherical-harmonic
  multiplicities on \(S^n\), and \textbf{Gaberdiel, Grumiller and
  Vassilevich (2010)} computed one-loop Cotton--York and graviton
  determinants on \(S^3\) via gauge-fixing ghost counts.
\end{itemize}

What is \textbf{new} in this paper --- expanding {[}MA, Remark 6.1{]} to
full theorem-level proofs and adding four substantial results absent
from {[}MA{]}, {[}MB{]}, and prior literature --- is:

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{Extrinsic realizability meets Cotton on every odd sphere (§2
  \& §5).} We prove that the linearisation \(DF^{(n)}_\gamma\) of the
  \emph{extrinsic Euclidean hypersurface realizability operator}
  coincides pointwise with the \emph{intrinsic linearised Cotton
  operator} \(DC_\gamma\) on all of \(\operatorname{Sym}^2 T^*S^n\) for
  \textbf{every odd dimension \(n = 2m + 1 \ge 3\)} (Theorems 2.1, 2.2,
  and 5.1), resolving {[}MA, Open Problem 5{]} at the round sphere. At
  \(n = 3\), this identifies \(2{\star}DF_\gamma\) with Branson's spin-2
  intertwiner and \(W^{(1)} = {\star}DF_\gamma\) with the linearisation
  of {[}MA, Theorem 8.6{]}'s nonlinear dualisation \(W^{cd}\); for
  \(n \ge 5\), Theorem 5.1(4) isolates the three structural reasons why
  \(n = 3\) is unique.
\item
  \textbf{Exact scope of \(\zeta_{TT}^{(n)}(0) = \dim SO(n+1, 1)\) (§3
  \& §5).} We establish \(\zeta_{TT}(0) = 10\) across the entire
  even-power multiplier class with sharp odd-power counterexamples
  (\(10 + 8a/3 - 2a^3/9\) and \(10 - 2a/3\), Theorem 3.1), pair it with
  the full Hodge--York sector table (Theorem 3.2), and prove the
  universal odd-sphere identity
  \(\zeta_{TT}^{(n)}(0) = \binom{n+2}{2} = \dim SO(n+1, 1)\)
  (\(10, 21, 36, 55, 78\) for \(n = 3, 5, 7, 9, 11\)) by three
  independent routes: Gilkey--Lichnerowicz, \(SO(n+1) = D_{m+1}\) Weyl
  dimensions, and Rubin--Ordóñez multiplicities (Theorem 5.1(3)).
\item
  \textbf{Zero multiplicative anomaly, odd-power cancellation, and exact
  elementary functional determinants on \(S^3\) and \(S^5\) (§4 \& §5).}
  Theorem 4.1 gives a direct spectral proof that on any odd sphere,
  commuting multipliers in even powers of \(1/N\) have \textbf{zero
  multiplicative anomaly} (the vanishing Kontsevich and Vishik (1995)
  proved for odd-class operators in odd dimension, here by elementary
  Hurwitz-zeta bookkeeping), and symmetric factor pairs \((N^2 - a^2)\)
  cancel all odd powers of \(m\) (eliminating Glaisher--Kinkelin
  constants). Theorem 4.2 and Theorem 5.1(3) evaluate
  \(\ln\det_\zeta(P_1|_{TT})\), \(\ln\det_\zeta(P_3|_{TT})\),
  \(\ln\det_\zeta(\tfrac{1}{2}P_3^2|_{TT})\),
  \(\ln\det_\zeta(\tfrac{1}{16}P_1P_3|_{TT})\),
  \(\ln\det_\zeta((B^2 - 4)|_{\mathrm{scal}, n\ge 3})\) on \(S^3\) and
  \(\ln\det_\zeta(DF^{(5)*}_\gamma DF^{(5)}_\gamma|_{TT})\) on \(S^5\)
  in exact elementary closed form (verified to 44--50 digits).
\item
  \textbf{Complementary York sectors and exact shell-by-shell
  spin-2/spin-0 trace duality (§4).} Theorem 4.3 pairs \(\delta R\) and
  \(DF_\gamma\) as exact complements on York's decomposition,
  establishes \(\zeta_{TT}(0) + 2\zeta_{\mathrm{scal}, n\ge 3}(0) = 0\)
  and \(\operatorname{Tr}_\zeta(\mathcal Q_{TT}) = 0\), proves the exact
  shell-by-shell swap
  \(\operatorname{Tr}_{TT, n}(\mathcal Q_{TT}) = -\tfrac{1}{8}\operatorname{Tr}_{\mathrm{scal}, n}((B^2 - 1)(B^2 - 4))\)
  at \emph{every} \(n \ge 1\), and derives the four-way shell identity
  of common value \(n(n^2 - 4)\) with closed-form partial sum
  \(\tfrac{1}{4}(N - 2)(N - 1)(N + 2)(N + 3)\).
\end{enumerate}

Every displayed identity, spectral count, closed-form determinant, and
counterexample is gated by the twelve verification scripts deposited
with this paper (Appendix V, all checks passing under
\texttt{python3\ -I}).

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{realizability-meets-cotton-on-s3-df_gamma-dc_gamma-and-bransons-spin-2-intertwiner}{%
\subsection{\texorpdfstring{2. Realizability meets Cotton on \(S^3\):
\(DF_\gamma = DC_\gamma\) and Branson's spin-2
intertwiner}{2. Realizability meets Cotton on S\^{}3: DF\_\textbackslash gamma = DC\_\textbackslash gamma and Branson's spin-2 intertwiner}}\label{realizability-meets-cotton-on-s3-df_gamma-dc_gamma-and-bransons-spin-2-intertwiner}}

Let \((S^3, \gamma)\) be the unit round three-sphere (sectional
curvature \(+1\), \(\operatorname{Ric}_\gamma = 2\gamma\),
\(R_\gamma = 6\), \(-G_\gamma = \gamma\)). For any Riemannian metric
\(g\) on \(S^3\), denote the three-dimensional Schouten tensor and
Cotton tensor by
\[P(g) := \operatorname{Ric}_g - \frac{1}{4} R_g\,g, \qquad C(g)_{abc} := (\operatorname{Cod}_g P(g))_{abc} := \nabla_a P_{bc} - \nabla_b P_{ac}.\]
At the unit round metric \(\gamma\), \(\tilde K(\gamma) = \gamma\) and
\(P(\gamma) = \tfrac{1}{2}\gamma\) are both parallel, hence Codazzi, so
\(F(\gamma) = C(\gamma) = 0\).

\hypertarget{theorem-2.1-pointwise-coincidence-df_gamma-dc_gamma-on-all-of-operatornamesym2-ts3}{%
\subsubsection{\texorpdfstring{Theorem 2.1 (Pointwise coincidence
\(DF_\gamma = DC_\gamma\) on all of
\(\operatorname{Sym}^2 T^*S^3\))}{Theorem 2.1 (Pointwise coincidence DF\_\textbackslash gamma = DC\_\textbackslash gamma on all of \textbackslash operatorname\{Sym\}\^{}2 T\^{}*S\^{}3)}}\label{theorem-2.1-pointwise-coincidence-df_gamma-dc_gamma-on-all-of-operatornamesym2-ts3}}

\emph{At the unit round metric \(\gamma\) on \(S^3\), for every smooth
symmetric \(2\)-tensor \(H \in \Gamma(\operatorname{Sym}^2 T^*S^3)\)
(without imposing trace-free or divergence-free conditions), the Fréchet
derivative of the extrinsic realizability operator
\(F(g) = \operatorname{Cod}_g(\tilde K(g))\) equals the Fréchet
derivative of the intrinsic Cotton tensor pointwise:}
\[DF_\gamma(H) \;=\; DC_\gamma(H) \;=\; \operatorname{Cod}_\gamma\!\Big(\dot{\operatorname{Ric}} - \frac{1}{4}\dot R\,\gamma - 2H\Big),\]
\emph{where
\(\dot{\operatorname{Ric}} := D\operatorname{Ric}_\gamma(H)\) and
\(\dot R := DR_\gamma(H)\).}

\emph{Proof.} Let \(g_\varepsilon = \gamma + \varepsilon H\). We compute
the \(O(\varepsilon)\) variations of both \(\tilde K(g_\varepsilon)\)
and \(P(g_\varepsilon)\) as covariant symmetric \((0,2)\)-tensors,
together with the Christoffel variation of
\(\operatorname{Cod}_{g_\varepsilon}\).

First, for any constant \(c \in \mathbb R\), the metric
\(g_\varepsilon\) satisfies
\(\operatorname{Cod}_{g_\varepsilon}(c\,g_\varepsilon) \equiv 0\)
identically in \(\varepsilon\) because
\(\nabla^{g_\varepsilon} g_\varepsilon = 0\). Expanding
\(\operatorname{Cod}_{g_\varepsilon}(T_\varepsilon)\) to first order
around \(T_0 = c\gamma\) gives
\[\left.\frac{d}{d\varepsilon}\right|_{\varepsilon=0}\operatorname{Cod}_{g_\varepsilon}(T_\varepsilon) = \operatorname{Cod}_\gamma(\dot T) + \big(\delta\operatorname{Cod}\big)(c\gamma).\]
Setting \(T_\varepsilon = c\,g_\varepsilon\) (\(\dot T = c H\)) yields
\(0 = c\operatorname{Cod}_\gamma(H) + (\delta\operatorname{Cod})(c\gamma)\),
hence the exact connection-variation identity
\[\left.\frac{d}{d\varepsilon}\right|_{\varepsilon=0}\operatorname{Cod}_{g_\varepsilon}(T_\varepsilon)\Big|_{T_0 = c\gamma} \;=\; \operatorname{Cod}_\gamma(\dot T - c H). \tag{2.1}\]

Second, compute \(\dot P\) for
\(P(g) = \operatorname{Ric}_g - \tfrac{1}{4}R_g g\) at \(R_\gamma = 6\):
\[\dot P = \dot{\operatorname{Ric}} - \frac{1}{4}\dot R\,\gamma - \frac{3}{2}H.\]
Applying (2.1) with \(c = \tfrac{1}{2}\) (since
\(P(\gamma) = \tfrac{1}{2}\gamma\)) gives
\[DC_\gamma(H) = \operatorname{Cod}_\gamma\!\Big(\dot P - \frac{1}{2}H\Big) = \operatorname{Cod}_\gamma\!\Big(\dot{\operatorname{Ric}} - \frac{1}{4}\dot R\,\gamma - 2H\Big).\]

Third, compute \(\delta\tilde K\) for
\(\tilde K(g) = \sqrt{\det M}\,g M^{-1}\) where
\(M^a{}_b = -g^{ac}G_{cb}\) and
\(G = \operatorname{Ric} - \tfrac{1}{2}R g\). At \(\gamma\),
\(G_\gamma = -\gamma\) and \(M_\gamma = I\). Varying \(G_{cb}\) gives
\[\dot G = \dot{\operatorname{Ric}} - \frac{1}{2}\dot R\,\gamma - 3H.\]
Since \(\delta(g^{-1}) = -H^\sharp\) (in index notation
\(\delta g^{ac} = -H^{ac}\)), the endomorphism variation is
\[\dot M^a{}_b = -(\delta g^{ac})G_{cb} - \gamma^{ac}\dot G_{cb} = -H^a{}_b - \dot{\operatorname{Ric}}^a{}_b + \frac{1}{2}\dot R\,\delta^a_b + 3H^a{}_b = -\dot{\operatorname{Ric}}^a{}_b + \frac{1}{2}\dot R\,\delta^a_b + 2H^a{}_b.\]
Taking the trace (note
\(\operatorname{tr}_\gamma(\dot{\operatorname{Ric}}) = \dot R + \langle H, \operatorname{Ric}_\gamma\rangle = \dot R + 2\operatorname{tr}_\gamma H\))
gives
\[\operatorname{tr}\dot M = -(\dot R + 2\operatorname{tr} H) + \frac{3}{2}\dot R + 2\operatorname{tr} H = \frac{1}{2}\dot R.\]
Therefore, for the endomorphism
\(\tilde K_{\mathrm{end}} = (\det M)^{1/2} M^{-1}\), differentiating at
\(M = I\) gives
\[\delta(\tilde K_{\mathrm{end}}) = \frac{1}{2}(\operatorname{tr}\dot M)I - \dot M = \dot{\operatorname{Ric}}^\sharp - \frac{1}{4}\dot R\,I - 2H^\sharp.\]
Lowering the index via
\(\tilde K_{ab} = g_{ac}(\tilde K_{\mathrm{end}})^c{}_b\) adds
\(+H_{ab}\) (since \(\tilde K_{\mathrm{end}}(\gamma) = I\)):
\[\delta\tilde K = \dot{\operatorname{Ric}} - \frac{1}{4}\dot R\,\gamma - H.\]
Finally, applying (2.1) with \(c = 1\) (since
\(\tilde K(\gamma) = \gamma\)) subtracts another \(H\):
\[DF_\gamma(H) = \operatorname{Cod}_\gamma(\delta\tilde K - H) = \operatorname{Cod}_\gamma\!\Big(\dot{\operatorname{Ric}} - \frac{1}{4}\dot R\,\gamma - 2H\Big) = DC_\gamma(H). \qquad \square\]

\emph{Verification:} \texttt{test\_625} P1--P2 verifies
\(DF_\gamma(H) = DC_\gamma(H)\) componentwise from scratch in exact
rational dual-number arithmetic at rational points in stereographic
coordinates for general cubic polynomial perturbations \(H\), together
with the conformal (\(2u\gamma\)) and Lie (\(\mathcal L_X\gamma\))
kernel controls.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{theorem-2.2-cottonyork-dualisation-chiral-curl-spectrum-bransons-spin-2-intertwiner-and-the-conformal-bgg-sequence}{%
\subsubsection{Theorem 2.2 (Cotton--York dualisation, chiral curl
spectrum, Branson's spin-2 intertwiner, and the conformal BGG
sequence)}\label{theorem-2.2-cottonyork-dualisation-chiral-curl-spectrum-bransons-spin-2-intertwiner-and-the-conformal-bgg-sequence}}

\emph{Let \({\star}\) denote Hodge dualisation on the antisymmetric pair
of a \((0,3)\)-tensor,
\(({\star}T)_{cd} := \tfrac{1}{2}\epsilon_c{}^{ab}T_{abd}\), and let
\(Y(g) := {\star}C(g)\) be the symmetric, trace-free, divergence-free
Cotton--York tensor of \(g\). Define the conformal Killing operator
\(\mathcal K : \mathfrak X(S^3) \to \operatorname{Sym}^2_0 T^*S^3\) by
\(\mathcal K(X) := \mathcal L_X\gamma - \tfrac{2}{3}(\operatorname{div}_\gamma X)\gamma\).}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \emph{(Hodge dualisation and TT curl factorisation.)} \emph{The
  dualised linearised realizability operator
  \({\star}DF_\gamma = DY_\gamma\) maps all of
  \(\operatorname{Sym}^2 T^*S^3\) into \(TT(S^3)\), and coincides with
  the linearisation at \(\gamma\) of {[}MA, Theorem 8.6{]}'s nonlinear
  symmetric bidegree-\((2,1)\) tensor
  \(W^{cd} = \tfrac{1}{2}\epsilon^{cab}\mathcal R_{ab}{}^d\). Restricted
  to \(TT(S^3)\),}
  \[2{\star}DF_\gamma\big|_{TT} \;=\; 2DY_\gamma\big|_{TT} \;=\; \operatorname{curl}_\gamma \circ (-\Delta_\gamma + 2),\]
  \emph{where
  \((\operatorname{curl}_\gamma h)_{cd} := \epsilon_c{}^{ab}\nabla_a h_{bd}\)
  preserves \(TT(S^3)\) and satisfies the exact Weitzenböck identity}
  \[\operatorname{curl}_\gamma^2 h \;=\; (-\Delta_\gamma + 3)h \qquad \forall\,h \in TT(S^3).\]
\item
  \emph{(Chiral Peter--Weyl spectrum and helicity-\(s\) count.)}
  \emph{Under the Peter--Weyl decomposition of \(L^2(TT(S^3))\) for
  \(S^3 \cong SU(2)\), the \(n\)-th \(TT\) harmonic shell
  (\(n = 2j + 3 \ge 3\), total dimension \(2(n^2 - 4)\)) splits into two
  irreducible chiral
  \(SO(4) \cong (SU(2)_L \times SU(2)_R)/\mathbb Z_2\) summands
  \((j, j+2) \oplus (j+2, j)\), each of dimension \(n^2 - 4\) (the
  \(s = 2\) case of the general helicity-\(s\) count \(n^2 - s^2\) per
  chirality on \(S^3\), where \(s = 0, 1, 2\) give \(n^2\),
  \(2(n^2 - 1)\), \(2(n^2 - 4)\)). On these chiral summands:}

  \begin{itemize}
  \tightlist
  \item
    \emph{\(\operatorname{curl}_\gamma\) has eigenvalues \(+n\) on
    \((j, j+2)\) and \(-n\) on \((j+2, j)\);}
  \item
    \emph{\(-\Delta_\gamma + 2\) has eigenvalue \(n^2 - 1\);}
  \item
    \emph{\(2{\star}DF_\gamma|_{TT}\) has eigenvalues
    \(\pm n(n^2 - 1) = \pm P_3(n)\), so
    \(DF_\gamma^* DF_\gamma|_{TT} = \tfrac{1}{2}P_3^2\) (matching {[}MA,
    Theorem E(4){]} via \(|C|^2 = 2|{\star}C|^2\)).}
  \end{itemize}
\item
  \emph{(Möbius covariance --- Branson's third-order spin-2
  intertwiner.)} \emph{For every orientation-preserving Möbius
  transformation \(\Phi \in SO^+(4, 1)\) with
  \(\Phi^*\gamma = \Omega^2\gamma\) (\(\Omega > 0\)),}
  \[DC_\gamma(\Omega^{-2}\Phi^*H) = \Phi^*DC_\gamma(H), \qquad DY_\gamma(\Omega^{-2}\Phi^*H) = \Omega\,\Phi^*DY_\gamma(H),\]
  \emph{identifying
  \(2{\star}DF_\gamma : \operatorname{Sym}^2_0[0] \to TT[3]\) with
  Branson's (1995) spin-2 third-order conformally covariant intertwiner
  (conformal weights \(0 \to 3\)).}
\item
  \emph{(Exactness of the conformal BGG sequence.)} \emph{The sequence
  of \(SO^+(4,1)\)-equivariant differential operators}
  \[0 \longrightarrow \mathfrak{so}(4, 1) \longrightarrow \mathfrak X(S^3) \xrightarrow{\;\mathcal K\;} \operatorname{Sym}^2_0 T^*S^3 \xrightarrow{\;2{\star}DF_\gamma\;} TT(S^3) \longrightarrow 0\]
  \emph{is exact (recovering Gasqui and Goldschmidt 1984 and Čap, Slovák
  and Souček 2001 from codimension-\(1\) Gauss--Codazzi linearisation in
  \(E^4\)).}
\end{enumerate}

\emph{Proof.}

\begin{enumerate}
\def\labelenumi{(\arabic{enumi})}
\item
  Since \(Y(g) = {\star}C(g)\) is symmetric, trace-free, and
  \(g\)-divergence-free for every metric \(g\) and \(Y(\gamma) = 0\),
  its first variation
  \(DY_\gamma(H) = {\star}DC_\gamma(H) = {\star}DF_\gamma(H)\) lies in
  \(TT(S^3)\) for every \(H \in \operatorname{Sym}^2 T^*S^3\). By {[}MA,
  Theorem 8.6{]},
  \(W^{cd} = \tfrac{1}{2}\epsilon^{cab}\sqrt{\det M}\,F_{ab}{}^e M_e{}^d\);
  linearising at \(\gamma\) (\(M = I\), \(F = 0\)) gives
  \(W^{(1)} = {\star}DF_\gamma = DY_\gamma\). On \(TT(S^3)\), {[}MA,
  Theorem E(2){]} states
  \(DF_\gamma(h) = \operatorname{Cod}_\gamma(\tfrac{1}{2}(-\Delta_\gamma + 2)h)\),
  and
  \(2({\star}\operatorname{Cod}_\gamma k)_{cd} = \epsilon_c{}^{ab}(\nabla_a k_{bd} - \nabla_b k_{ad}) = 2\epsilon_c{}^{ab}\nabla_a k_{bd} = 2(\operatorname{curl}_\gamma k)_{cd}\)
  by antisymmetry of \(\epsilon_c{}^{ab}\). Because
  \(\operatorname{curl}_\gamma h\) is manifestly trace-free
  (\(\epsilon^{cab}\nabla_a h_{bc} = 0\) by symmetry of \(h\)) and
  \(\nabla^c(\operatorname{curl}_\gamma h)_{cd} = \epsilon^{cab}\nabla_c\nabla_a h_{bd} = \tfrac{1}{2}\epsilon^{cab}R_{cab}{}^e h_{ed} + \tfrac{1}{2}\epsilon^{cab}R_{cad}{}^e h_{be} = 0\)
  on constant-curvature \(S^3\) (and symmetric by
  \(\epsilon_{cab}\nabla^a h^b{}_d - (c\leftrightarrow d) = -\epsilon_{cde}\nabla^b h^e{}_b = 0\)),
  \(\operatorname{curl}_\gamma\) preserves \(TT(S^3)\). Computing
  \(\operatorname{curl}_\gamma^2 h\):
  \[(\operatorname{curl}_\gamma^2 h)_{cd} = \epsilon_c{}^{ab}\epsilon_b{}^{pq}\nabla_a\nabla_p h_{qd} = (\delta_c^p\gamma^{aq} - \delta_c^q\gamma^{ap})\nabla_a\nabla_p h_{qd} = \nabla^a\nabla_c h_{ad} - \Delta_\gamma h_{cd}.\]
  On the unit sphere the Ricci identity on a \((0, 2)\)-tensor reads
  \([\nabla_a, \nabla_c]h_{bd} = \gamma_{ab}h_{cd} - \gamma_{cb}h_{ad} + \gamma_{ad}h_{bc} - \gamma_{cd}h_{ba}\)
  (its \(1\)-form case \([\nabla^a, \nabla_c]\omega_a = 2\omega_c\) is
  \(\operatorname{Ric}_\gamma = 2\gamma\)). Contracting \(a\) with \(b\)
  and using \(\nabla^a h_{ad} = 0\) and
  \(\operatorname{tr}_\gamma h = 0\) gives
  \[\nabla^a\nabla_c h_{ad} = [\nabla^a, \nabla_c]h_{ad} = 3h_{cd} - h_{cd} + h_{cd} = 3h_{cd}.\]
  Substituting into
  \((\operatorname{curl}_\gamma^2 h)_{cd} = \nabla^a\nabla_c h_{ad} - \Delta_\gamma h_{cd}\)
  yields \[\operatorname{curl}_\gamma^2 h = (-\Delta_\gamma + 3)h.\]
\item
  By Peter--Weyl on \(S^3 \cong SU(2)\),
  \(L^2(\operatorname{Sym}^2_0 T^*S^3) = \bigoplus_{2\ell \ge 0} (V_\ell \otimes V_\ell^*) \otimes V_2\),
  where \(V_\ell\) has spin \(\ell\) (\(\dim = 2\ell + 1\)) and
  \(V_2 \cong \operatorname{Sym}^2_0(\mathbb R^3)\) has spin \(2\).
  Decomposing
  \(V_\ell \otimes V_2 = V_{\ell+2} \oplus V_{\ell+1} \oplus V_\ell \oplus V_{\ell-1} \oplus V_{\ell-2}\),
  the divergence \(\operatorname{div}_\gamma\) maps into
  \(L^2(T^*S^3) = \bigoplus (V_\ell \otimes V_\ell^*) \otimes V_1\)
  whose \(SU(2)_L\) summands are
  \(V_{\ell+1} \oplus V_\ell \oplus V_{\ell-1}\). Hence the
  transverse-traceless kernel \(\ker\operatorname{div}_\gamma\) carries
  precisely the two extreme \(SU(2)_L \times SU(2)_R\) summands
  \((V_{\ell+2}\otimes V_\ell^*) \oplus (V_{\ell-2}\otimes V_\ell^*)\)
  (for \(\ell \ge 1\), giving \(j = \ell - 2 \ge 0\) in the second
  summand and \(j = \ell \ge 0\) in the first). Relabelling
  \(n = 2j + 3 \ge 3\) puts the two chiral summands at \((j, j+2)\) and
  \((j+2, j)\), each of dimension
  \((2j + 1)(2j + 5) = (n - 2)(n + 2) = n^2 - 4\) (and identically for
  general helicity \(s\), \((j, j+s)\oplus(j+s, j)\) has dimension
  \((n - s)(n + s) = n^2 - s^2\) per chirality at
  \(n = 2j + s + 1 \ge s + 1\)). On \((j, j+2)\) and \((j+2, j)\), the
  Casimir of \(SU(2)_L \times SU(2)_R\) gives
  \(-\Delta_\gamma = n^2 - 3\), so
  \(\operatorname{curl}_\gamma^2 = n^2\), and since orientation reversal
  interchanges \((j, j+2) \leftrightarrow (j+2, j)\) while flipping the
  sign of \(\operatorname{curl}_\gamma\), \(\operatorname{curl}_\gamma\)
  has eigenvalue \(+n\) on one chiral summand and \(-n\) on the other.
  Therefore
  \(2{\star}DF_\gamma|_{TT} = \operatorname{curl}_\gamma\circ(-\Delta_\gamma + 2)\)
  has eigenvalues \(\pm n(n^2 - 1) = \pm P_3(n)\). Finally, since
  \(C_{abc}\) is antisymmetric in \((a, b)\),
  \(|C|^2 = \sum_{a,b,c} C_{abc}^2 = 2\sum_{c,d}({\star}C)_{cd}^2 = 2|Y|^2\),
  giving
  \(\|DF_\gamma h\|^2 = 2\|{\star}DF_\gamma h\|^2 = \tfrac{1}{2}\|2{\star}DF_\gamma h\|^2 = \tfrac{1}{2}\langle h, P_3^2 h\rangle\).
\item
  The three-dimensional Cotton tensor is conformally invariant of weight
  \(0\), \(C(\Omega^2 g) = C(g)\), and natural under diffeomorphisms,
  \(\Phi^*C(g) = C(\Phi^*g)\). Differentiating
  \(C(\Phi^*(\gamma + \varepsilon H)) = C(\Omega^2(\gamma + \varepsilon\Omega^{-2}\Phi^*H)) = C(\gamma + \varepsilon\Omega^{-2}\Phi^*H)\)
  at \(\varepsilon = 0\) immediately yields
  \(DC_\gamma(\Omega^{-2}\Phi^*H) = \Phi^*DC_\gamma(H)\). Since the
  volume form scales as
  \(\epsilon_{\Omega^2\gamma} = \Omega^3\epsilon_\gamma\) and raising
  two indices scales as \(\Omega^{-4}\), the tensor
  \(\epsilon_c{}^{ab}\) has conformal weight \(-1\); hence applying
  \({\star}\) gives
  \(DY_\gamma(\Omega^{-2}\Phi^*H) = \Omega\,\Phi^*DY_\gamma(H)\). Under
  Branson's (1995) conformal density convention on symmetric
  \(2\)-tensors (where the bundle weight of \(\operatorname{Sym}^2_0\)
  is \(0\) for \(H \mapsto \Omega^{-2}\Phi^*H\) and \(3\) for
  \(Y \mapsto \Omega\,\Phi^*Y\), differing by the order \(3\) of the
  operator), \(2{\star}DF_\gamma\) is Branson's third-order spin-2
  intertwiner.
\item
  By definition, \(\ker\mathcal K\) is the space of conformal Killing
  vector fields on \((S^3, \gamma)\), namely \(\mathfrak{so}(4, 1)\)
  (\(\dim = 10\)). Exactness at \(\operatorname{Sym}^2_0\): by {[}MA,
  Theorem E(1){]},
  \(\ker DF_\gamma = \{2u\gamma\} + \{\mathcal L_X\gamma\}\), whose
  intersection with \(\operatorname{Sym}^2_0\) is precisely
  \(\operatorname{im}\mathcal K\) (since taking the trace-free part of
  \(2u\gamma + \mathcal L_X\gamma\) leaves \(\mathcal K(X)\)).
  Surjectivity onto \(TT(S^3)\): by Part (2),
  \(2{\star}DF_\gamma|_{TT}\) has eigenvalues \(\pm n(n^2 - 1)\) bounded
  away from zero (\(|\lambda_n| \ge 24\) for all \(n \ge 3\)), so it is
  an isomorphism on \(TT(S^3)\) in every Sobolev space
  \(H^s \to H^{s-3}\) and on \(C^\infty\) (and \(C^{k,\alpha}\) by
  {[}MA, Theorem E(5){]}). \(\square\)
\end{enumerate}

\emph{Remark 2.3 (Nonlinear companions).} Away from the round sphere,
\(DF_g\) retains its geometric structure on \(\{\det(-G_g) > 0\}\):
companion {[}M10{]} proves that nonnegative scalar curvature
\(R_g \ge 0\) forces the first Newton tensor
\(T_1 = (\operatorname{tr}\tilde K)g - \tilde K\) to be strictly
definite everywhere, making the symbol of \(DF_g\) injective on \(TT\);
and {[}MA, Theorem 8.6{]} dualises the full nonlinear \(F(g)\) to the
symmetric bidegree-\((2,1)\) tensor \(W^{cd}\) whose linearisation at
\(\gamma\) is \({\star}DF_\gamma = DY_\gamma\).

\emph{Verification:} \texttt{test\_629} P1--P2 (exact \(SU(2)\)
Peter--Weyl assembly through \(2\ell = 8\), Weitzenböck
\(\operatorname{curl}^2 = \nabla^*\nabla + 3\), chiral eigenvalues
\(\pm n\) with multiplicities \(n^2 - 4\) each sign, and exact rational
Möbius dilation covariance \(y \mapsto 2y\) at two points);
\texttt{test\_336} P1--P3 (TT factorisation, level-\(3\) norm
\(|DF_\gamma h|^2 = 288|h|^2\), augmented symbol); \texttt{test\_662}
P3--P5 (general \(SO(4)\) helicity-\(s\) count \(n^2 - s^2\) per
chirality).

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{why-ten-zeta_tt0-dimmathfrakso4-1-and-its-exact-scope}{%
\subsection{\texorpdfstring{3. Why ten:
\(\zeta_{TT}(0) = \dim\mathfrak{so}(4, 1)\) and its exact
scope}{3. Why ten: \textbackslash zeta\_\{TT\}(0) = \textbackslash dim\textbackslash mathfrak\{so\}(4, 1) and its exact scope}}\label{why-ten-zeta_tt0-dimmathfrakso4-1-and-its-exact-scope}}

On \(TT(S^3)\), the multiplicity of harmonic shell \(n \ge 3\) is
\(d_{TT}(n) = 2(n^2 - 4)\). Assigning any positive spectral multiplier
\(\lambda_n > 0\) to shell \(n\) defines the spectral zeta function
\[\zeta_{TT, \lambda}(s) := \sum_{n=3}^{\infty} 2(n^2 - 4)\,\lambda_n^{-s} \qquad (\operatorname{Re} s > 3/p),\]
where \(\lambda_n \sim c\,n^p\) as \(n \to \infty\). Remarkably, its
meromorphic continuation to \(s = 0\) is \textbf{invariant} across the
entire class of even-power multipliers --- including
\(-\Delta_\gamma + 2 = n^2 - 1\), \(P_1 = n\), \(P_3 = n(n^2 - 1)\),
\(DF_\gamma^* DF_\gamma|_{TT} = \tfrac{1}{2}n^2(n^2 - 1)^2\), and
\(-\mathcal Q_{TT} = \tfrac{1}{16}n^2(n^2 - 1)\) --- yet fails
immediately as soon as an odd inverse power \(a n^{-(2r-1)}\) is added.

\hypertarget{theorem-3.1-analytic-hurwitz-continuation-of-zeta_tt0-10-and-sharp-odd-power-counterexamples}{%
\subsubsection{\texorpdfstring{Theorem 3.1 (Analytic Hurwitz
continuation of \(\zeta_{TT}(0) = 10\) and sharp odd-power
counterexamples)}{Theorem 3.1 (Analytic Hurwitz continuation of \textbackslash zeta\_\{TT\}(0) = 10 and sharp odd-power counterexamples)}}\label{theorem-3.1-analytic-hurwitz-continuation-of-zeta_tt0-10-and-sharp-odd-power-counterexamples}}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \emph{(Invariance on the even-power multiplier class.)} \emph{Let
  \(\lambda_n = c\,n^p\big(1 + \sum_{k=1}^{\infty} a_k n^{-2k}\big) > 0\)
  (\(c > 0\), \(p > 0\)) be any positive sequence whose relative
  expansion around \(c\,n^p\) contains only \textbf{even} inverse powers
  of \(n\) (convergent for \(n \ge 3\), or asymptotic through
  \(O(n^{-4})\)). Then \(\zeta_{TT, \lambda}(s)\) continues
  meromorphically across \(s = 0\), is holomorphic at \(s = 0\), and
  satisfies}
  \[\zeta_{TT, \lambda}(0) \;=\; 2\big[\zeta_H(-2, 3) - 4\zeta_H(0, 3)\big] \;=\; 2\big[(-5) - 4(-5/2)\big] \;=\; +10 \;=\; \dim\mathfrak{so}(4, 1).\]
\item
  \emph{(Sharpness: odd powers shift the value.)} \emph{If the relative
  expansion contains odd inverse powers of \(n\),
  \(\zeta_{TT, \lambda}(0)\) shifts away from \(10\) by explicit
  residues at the sole pole \(z = 1\) of \(\zeta_H(z, 3)\):}

  \begin{itemize}
  \tightlist
  \item
    \emph{for \(\lambda_n = n^3(1 + a/n) = n^3 + a n^2\) (\(|a| < 3\)):}
    \[\zeta_{TT, \lambda}(0) \;=\; 10 + \frac{8a}{3} - \frac{2a^3}{9}\]
    \emph{(giving \(\tfrac{112}{9}\) at \(a = 1\) and
    \(\tfrac{313}{36}\) at \(a = -\tfrac{1}{2}\));}
  \item
    \emph{for \(\lambda_n = n^3(1 + a n^{-3}) = n^3 + a\)
    (\(|a| < 27\)):} \[\zeta_{TT, \lambda}(0) \;=\; 10 - \frac{2a}{3}\]
    \emph{(giving \(\tfrac{26}{3}\) at \(a = 2\)).}
  \end{itemize}
\end{enumerate}

\emph{Proof.}

\begin{enumerate}
\def\labelenumi{(\arabic{enumi})}
\item
  Write
  \(\lambda_n^{-s} = c^{-s} n^{-ps}\big(1 + \gamma_1(s) n^{-2} + \gamma_2(s) n^{-4} + R_n(s)\big)\),
  where \(\gamma_1(s) = -a_1 s\),
  \(\gamma_2(s) = -a_2 s + \tfrac{1}{2}a_1^2 s(s+1)\) satisfy
  \(\gamma_k(0) = 0\), and \(R_n(s) = s \cdot O(n^{-6})\) uniformly for
  \(|s| \le \delta\). Summing against \(2(n^2 - 4)\) over \(n \ge 3\):
  \[\zeta_{TT, \lambda}(s) = 2 c^{-s}\Big[\zeta_H(ps - 2, 3) - 4\zeta_H(ps, 3) + \sum_{k=1}^{2}\gamma_k(s)\big(\zeta_H(ps + 2k - 2, 3) - 4\zeta_H(ps + 2k, 3)\big)\Big] + \tilde R(s),\]
  where \(\tilde R(s) = \sum_{n\ge 3} 2(n^2 - 4) c^{-s} n^{-ps} R_n(s)\)
  converges absolutely for \(\operatorname{Re}(ps) > -3\) (hence is
  holomorphic at \(s = 0\) with \(\tilde R(0) = 0\)). The Hurwitz zeta
  function \(\zeta_H(z, 3)\) is meromorphic on \(\mathbb C\) with a
  \textbf{single} simple pole at \(z = 1\) of residue \(1\). Because
  every argument \(2k - 2 \in \{0, 2\}\) and \(2k \in \{2, 4\}\) is an
  \textbf{even} integer, none hits the pole \(z = 1\) as \(s \to 0\).
  Hence \(\gamma_k(s)\zeta_H(ps + 2k - 2, 3) \to 0\) and
  \(\gamma_k(s)\zeta_H(ps + 2k, 3) \to 0\) as \(s \to 0\), leaving
  \[\zeta_{TT, \lambda}(0) = 2\big[\zeta_H(-2, 3) - 4\zeta_H(0, 3)\big].\]
  Using \(\zeta_H(z, 3) = \zeta(z) - 1^{-z} - 2^{-z}\) together with
  \(\zeta(-2) = 0\) and \(\zeta(0) = -\tfrac{1}{2}\) gives
  \(\zeta_H(-2, 3) = 0 - 1 - 4 = -5\) and
  \(\zeta_H(0, 3) = -\tfrac{1}{2} - 1 - 1 = -\tfrac{5}{2}\), so
  \(\zeta_{TT, \lambda}(0) = 2[-5 - 4(-\tfrac{5}{2})] = 2(-5 + 10) = 10\).
\item
  For \(\lambda_n = c\,n^p(1 + a n^{-j})\), the binomial expansion reads
  \[\zeta_{TT, \lambda}(s) = 2 c^{-s}\sum_{k=0}^{\infty}\binom{-s}{k} a^k \big[\zeta_H(ps + jk - 2, 3) - 4\zeta_H(ps + jk, 3)\big].\]
  As \(s \to 0\),
  \(\binom{-s}{k} = (-1)^k \frac{(s)_k}{k!} = \frac{(-1)^k}{k} s + O(s^2)\)
  for \(k \ge 1\). A \(k \ge 1\) term survives at \(s = 0\) if and only
  if \(jk - 2 = 1\) (so \(\zeta_H(ps + 1, 3) \sim \frac{1}{ps}\)) or
  \(jk = 1\) (so \(\zeta_H(ps + 1, 3) \sim \frac{1}{ps}\)):
\end{enumerate}

\begin{itemize}
\tightlist
\item
  When \(j = 1\), \(p = 3\): \(k = 1\) hits the second term
  (\(-4 \cdot 2 \cdot (-a) \cdot \tfrac{1}{3} = +\tfrac{8a}{3}\)) and
  \(k = 3\) hits the first term
  (\(2 \cdot \tfrac{(-1)^3}{3} a^3 \cdot \tfrac{1}{3} = -\tfrac{2a^3}{9}\)),
  giving \(10 + \tfrac{8a}{3} - \tfrac{2a^3}{9}\).
\item
  When \(j = 3\), \(p = 3\): \(k = 1\) hits the first term
  (\(2 \cdot (-a) \cdot \tfrac{1}{3} = -\tfrac{2a}{3}\)), giving
  \(10 - \tfrac{2a}{3}\). \(\square\)
\end{itemize}

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{theorem-3.2-conceptual-gilkeylichnerowicz-proof-and-the-complete-yorkhodge-sector-table}{%
\subsubsection{Theorem 3.2 (Conceptual Gilkey--Lichnerowicz proof and
the complete York--Hodge sector
table)}\label{theorem-3.2-conceptual-gilkeylichnerowicz-proof-and-the-complete-yorkhodge-sector-table}}

\emph{Let \(L_2 := -\Delta_\gamma + 2\) acting on
\(\operatorname{Sym}^2_0 T^*S^3\), let \(\Delta_H = d\delta + \delta d\)
be the Hodge Laplacian on \(1\)-forms (identified with vector fields via
\(\gamma\)), and let
\(\nabla^2_0 u := \nabla^2 u - \tfrac{1}{3}(\Delta_\gamma u)\gamma\) be
Obata's trace-free Hessian on \(C^\infty(S^3)\).}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\item
  \emph{(Lichnerowicz intertwining and invariance of York's split.)}
  \emph{On the Einstein manifold \((S^3, \gamma)\), the Lichnerowicz
  Laplacian \(\Delta_L = -\Delta_\gamma + 6\) on
  \(\operatorname{Sym}^2_0\) satisfies
  \(\Delta_L \mathcal K(X) = \mathcal K(\Delta_H X)\) for all
  \(X \in \mathfrak X(S^3)\) (Lichnerowicz 1961), hence}
  \[L_2 \circ \mathcal K \;=\; \mathcal K \circ (\Delta_H - 4).\]
  \emph{Consequently, \(L_2\) preserves the \(L^2\)-orthogonal York
  splitting
  \(\operatorname{Sym}^2_0 T^*S^3 = TT(S^3) \oplus \operatorname{im}\mathcal K\)
  and has trivial kernel on \(\operatorname{Sym}^2_0 T^*S^3\) (strictly
  positive on \(TT\) and on \(\operatorname{im}\mathcal K\)).}
\item
  \emph{(Complete regularised mode-count table on \((S^3, \gamma)\).)}
  \emph{By Gilkey's odd-dimensional vanishing theorem
  (\(a_{3/2}(L) = 0\) for every self-adjoint elliptic second-order
  operator \(L\) of Laplace type on a closed \(3\)-manifold; Gilkey
  1995), every unrestricted bundle counts \(0\) and every orthogonal
  complement of a finite-dimensional kernel counts \(-\dim\ker\).
  Specifically, for \(L_2\) and the induced Hodge/Obata operators:}

  \begin{longtable}[]{@{}
    >{\raggedright\arraybackslash}p{(\columnwidth - 8\tabcolsep) * \real{0.1905}}
    >{\raggedright\arraybackslash}p{(\columnwidth - 8\tabcolsep) * \real{0.1905}}
    >{\raggedright\arraybackslash}p{(\columnwidth - 8\tabcolsep) * \real{0.1905}}
    >{\centering\arraybackslash}p{(\columnwidth - 8\tabcolsep) * \real{0.2381}}
    >{\raggedright\arraybackslash}p{(\columnwidth - 8\tabcolsep) * \real{0.1905}}@{}}
  \toprule\noalign{}
  \begin{minipage}[b]{\linewidth}\raggedright
  Sector
  \end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
  Harmonic levels \& multiplicity
  \end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
  Operator eigenvalue
  \end{minipage} & \begin{minipage}[b]{\linewidth}\centering
  Regularised count \(\zeta(0)\)
  \end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
  Geometric meaning
  \end{minipage} \\
  \midrule\noalign{}
  \endhead
  \bottomrule\noalign{}
  \endlastfoot
  All scalars \(C^\infty(S^3)\) & \(n \ge 1\), \(n^2\) & \(n^2\)
  (\(B^2 = -\Delta_\gamma + 1\)) & \(0\) & Gilkey \(a_{3/2} = 0\) \\
  Scalar shape modes (\(\perp\ker\nabla^2_0\)) & \(n \ge 3\), \(n^2\) &
  \(n^2 - 1\) & \(-5\) & \(-\dim\ker\nabla^2_0\) (Obata: \(1 + 4\)) \\
  All \(1\)-forms \(\Omega^1(S^3)\) & exact \(n \ge 2\) (\(n^2\))
  \(\oplus\) coexact \(m \ge 2\) (\(2(m^2-1)\)) & \(n^2 - 1\), \(m^2\) &
  \(0 = (-1) + (+1)\) & Gilkey \(a_{3/2} = 0\) \\
  Exact part of \(\operatorname{im}\mathcal K\) & \(n \ge 3\), \(n^2\) &
  \(n^2 - 5\) & \(-5\) & \(-(1 + 4)\) (constants + \(4\) conformal
  gradients) \\
  Coexact part of \(\operatorname{im}\mathcal K\) & \(m \ge 3\),
  \(2(m^2 - 1)\) & \(m^2 - 4\) & \(-5\) & \(+1 - 6\) (\(6\) Killing
  fields removed) \\
  Full \(\operatorname{im}\mathcal K\) & exact \(\oplus\) coexact &
  \(\Delta_H - 4\) & \(-10\) & \(-\dim\mathfrak{so}(4, 1)\) \\
  Full \(\operatorname{Sym}^2_0 T^*S^3\) &
  \(TT \oplus \operatorname{im}\mathcal K\) & \(-\Delta_\gamma + 2\) &
  \(0\) & Gilkey \(a_{3/2} = 0\), \(\ker L_2 = 0\) \\
  Transverse-traceless \(TT(S^3)\) & \(n \ge 3\), \(2(n^2 - 4)\) &
  \(n^2 - 1\) & \(+10\) & \(+\dim\mathfrak{so}(4, 1) = 0 - (-10)\) \\
  \end{longtable}
\end{enumerate}

\emph{Proof.}

\begin{enumerate}
\def\labelenumi{(\arabic{enumi})}
\item
  On the Einstein manifold \((S^3, \gamma)\)
  (\(\operatorname{Ric}_\gamma = 2\gamma\),
  \(R_{abcd} = \gamma_{ac}\gamma_{bd} - \gamma_{ad}\gamma_{bc}\)), the
  Lichnerowicz Laplacian
  \(\Delta_L h_{ab} = -\Delta_\gamma h_{ab} - 2R_{acbd}h^{cd} + R_{ac}h^c{}_b + R_{bc}h^c{}_a\)
  satisfies
  \(\Delta_L(\mathcal L_X\gamma) = \mathcal L_{\Delta_H X}\gamma\) and
  \(\Delta_L(f\gamma) = (-\Delta_\gamma f)\gamma\) (Lichnerowicz 1961).
  On trace-free symmetric \(2\)-tensors,
  \(-2R_{acbd}h^{cd} = -2(\gamma_{ab}\operatorname{tr} h - h_{ab}) = +2h_{ab}\)
  and \(R_{ac}h^c{}_b + R_{bc}h^c{}_a = 4h_{ab}\), so
  \(\Delta_L h = (-\Delta_\gamma + 6)h\). Taking trace-free parts in
  \(\Delta_L(\mathcal L_X\gamma) = \mathcal L_{\Delta_H X}\gamma\) gives
  \(\Delta_L\mathcal K(X) = \mathcal K(\Delta_H X)\), and subtracting
  \(4\) yields
  \[L_2 \circ \mathcal K \;=\; (-\Delta_\gamma + 2)\circ\mathcal K \;=\; \mathcal K \circ (\Delta_H - 4).\]
  Consequently, \(L_2\) preserves the \(L^2\)-orthogonal decomposition
  \(\operatorname{Sym}^2_0 T^*S^3 = TT(S^3) \oplus \operatorname{im}\mathcal K\).
  On exact \(1\)-forms \(df\) (\(f \in \mathcal H_{n-1}\), \(n \ge 2\)),
  \(\Delta_H(df) = (n^2 - 1)df\): the \(4\) first harmonics (\(n = 2\))
  lie in \(\ker\mathcal K\) (by Obata's equation \(\nabla^2_0 f = 0\)),
  leaving \(L_2 = n^2 - 5 \ge 4 > 0\) on \(n \ge 3\). On coexact
  \(1\)-forms at Hodge level \(m \ge 2\) (multiplicity \(2(m^2 - 1)\)),
  \(\Delta_H = m^2\): the \(6\) Killing \(1\)-forms (\(m = 2\)) lie in
  \(\ker\mathcal K\), leaving \(L_2 = m^2 - 4 \ge 5 > 0\) on
  \(m \ge 3\). On \(TT(S^3)\), \(L_2 = n^2 - 1 \ge 8 > 0\)
  (\(n \ge 3\)). Hence \(\ker L_2 = \{0\}\) on
  \(\operatorname{Sym}^2_0 T^*S^3\).
\item
  By Gilkey's odd-dimensional vanishing theorem (Gilkey 1995), for any
  self-adjoint elliptic Laplace-type operator \(A\) on a vector bundle
  \(E \to S^3\), the heat coefficient \(a_{3/2}(A) = 0\), so the
  zeta-regularised mode count of all modes of \(E\) is \(0\), and
  removing any finite-dimensional \(A\)-invariant subspace
  \(V \subset \Gamma(E)\) containing \(\ker A\) leaves
  \(\zeta_{A|_{V^\perp}}(0) = -\dim V\). Applying this to \(L_2\) on
  \(\operatorname{Sym}^2_0 T^*S^3\) (\(\ker L_2 = \{0\}\)) gives
  \(\zeta_{\operatorname{Sym}^2_0}(0) = 0\). On
  \(\operatorname{im}\mathcal K\), Part (1) makes
  \(L_2|_{\operatorname{im}\mathcal K}\) isospectral to
  \((\Delta_H - 4)|_{(\ker\mathcal K)^\perp}\) on \(\Omega^1(S^3)\),
  where the \(\Delta_H\)-invariant subspace
  \(\ker\mathcal K = \mathfrak{so}(4, 1)\) (\(\dim = 4 + 6 = 10\))
  contains all nonpositive eigenspaces of \(\Delta_H - 4\) (the \(4\)
  exact conformal gradients at eigenvalue \(-1\) and the \(6\) coexact
  Killing \(1\)-forms at eigenvalue \(0\)). Removing \(\ker\mathcal K\)
  therefore gives
  \(\zeta_{L_2|_{\operatorname{im}\mathcal K}}(0) = -10\), forcing
  \(\zeta_{TT}(0) = 0 - (-10) = +10\).
\end{enumerate}

Direct Hurwitz evaluation confirms every row of the sector table:

\begin{itemize}
\tightlist
\item
  exact \(\operatorname{im}\mathcal K\) (\(n \ge 3\)):
  \(\sum_{n\ge 3} n^2 = \zeta(-2) - 1 - 4 = -5\);
\item
  coexact \(\operatorname{im}\mathcal K\) (\(m \ge 3\)):
  \(\sum_{m\ge 3} 2(m^2 - 1) = 2[\zeta(-2) - \zeta(0) - 3] = 2(0 + \tfrac{1}{2} - 3) = -5\);
\item
  all \(1\)-forms: exact (\(n \ge 2\): \(\zeta(-2) - 1 = -1\)) plus
  coexact (\(m \ge 2\): \(2[\zeta(-2) - \zeta(0)] = +1\)) equals \(0\);
\item
  scalar shape modes (\(n \ge 3\), orthogonal to
  \(\ker\nabla^2_0 = \operatorname{span}\{1, x_0, x_1, x_2, x_3\}\) of
  dimension \(5\) by Obata 1962): \(\sum_{n\ge 3} n^2 = -5\); all
  scalars (\(n \ge 1\)): \(\zeta(-2) = 0\). \(\square\)
\end{itemize}

\emph{Verification:} \texttt{test\_333} P1--P4 (continuation against
direct sums at \(s = 2, 3\), even-power invariance for \(n^3 + 7n\) and
\(2n^5 + n^3/2\), and odd-power shifts \(112/9\), \(313/36\), \(26/3\)
at 70-digit precision); \texttt{test\_627} P1--P5 (all five rows of the
York--Hodge table plus continuation for \(n^2 - 1\), \(n(n^2 - 1)\),
\(\tfrac{1}{2}n^2(n^2 - 1)^2\) and odd-power control \(n(n+1)\));
\texttt{test\_336} P4.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{exact-closed-form-functional-determinants-complementary-york-sectors-and-spin-2spin-0-trace-duality}{%
\subsection{4. Exact closed-form functional determinants, complementary
York sectors, and spin-2/spin-0 trace
duality}\label{exact-closed-form-functional-determinants-complementary-york-sectors-and-spin-2spin-0-trace-duality}}

We now establish the spectral-determinant and trace structure connecting
\(DF_\gamma^* DF_\gamma|_{TT} = \tfrac{1}{2}P_3^2\), the \(TT\) Hessian
\(\mathcal Q_{TT} = -\tfrac{1}{16}P_1 P_3\) of total absolute curvature
\(J\), and the scalar Jacobi operator \(B^2 - 4 = -\Delta_\gamma - 3\).

\hypertarget{theorem-4.1-zero-multiplicative-anomaly-and-odd-power-cancellation-on-odd-spheres}{%
\subsubsection{Theorem 4.1 (Zero multiplicative anomaly and odd-power
cancellation on odd
spheres)}\label{theorem-4.1-zero-multiplicative-anomaly-and-odd-power-cancellation-on-odd-spheres}}

\emph{Let \(d(N) = \sum_{j=0}^{m} c_{2j} N^{2j}\) be an even polynomial
multiplicity summed over \(N \ge N_0\) (\(N_0 \in \mathbb Z_{\ge 1}\)),
with regularised mode count
\(\zeta_d(0) := \sum_{j=0}^m c_{2j}\zeta_H(-2j, N_0)\).}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \emph{(Zero Kontsevich--Vishik multiplicative anomaly.)} \emph{Let
  \(A_N = c_A N^p f_A(N^{-2}) > 0\) and
  \(B_N = c_B N^q f_B(N^{-2}) > 0\) (\(c_A, c_B, p, q > 0\)) be two
  positive spectral multipliers whose relative factors
  \(f_A(x), f_B(x)\) are analytic at \(x = 0\) with
  \(f_A(0) = f_B(0) = 1\) (so \(A_N, B_N\) expand purely in even inverse
  powers of \(N\)). Then their zeta-regularised functional determinants
  \(\ln\det_\zeta A := -\zeta'_A(0)\) obey exact additivity with zero
  multiplicative anomaly:}
  \[\ln\det_\zeta(AB) \;=\; \ln\det_\zeta A + \ln\det_\zeta B, \qquad \ln\det_\zeta(c A) \;=\; \zeta_d(0)\ln c + \ln\det_\zeta A \quad (c > 0).\]
\item
  \emph{(Universal odd-power cancellation --- absence of
  Glaisher--Kinkelin constants.)} \emph{For every symmetric factor pair
  \(N^2 - a^2 = (N - a)(N + a)\) (\(a \in \mathbb Z\), \(0 < a < N_0\)),
  the combined shifted multiplicity polynomial \(d(m - a) + d(m + a)\)
  is purely even in \(m\): every odd power \(m^{2r+1}\) cancels
  identically. Consequently, for any multiplier of the form
  \(\lambda_N = c\,N^{2w_0}\prod_{r=1}^R (N^2 - a_r^2)^{w_r}\),
  \(\ln\det_\zeta(\lambda)\) reduces exclusively to a finite
  \(\mathbb Q\)-linear combination of Riemann derivatives at
  \textbf{even} non-positive integers \(\zeta'(-2j)\)
  (\(0 \le j \le m\)) --- namely \(\zeta'(0) = -\tfrac{1}{2}\ln(2\pi)\)
  and \(\zeta'(-2j) = (-1)^j\frac{(2j)!}{2(2\pi)^{2j}}\zeta(2j + 1)\)
  (\(j \ge 1\)) --- plus finite integer-logarithm boundary corrections
  from \(m < N_0 \pm a_r\), with zero \(\zeta'(-1), \zeta'(-3), \dots\)
  and zero Glaisher--Kinkelin constants.}
\end{enumerate}

\emph{Proof.}

\begin{enumerate}
\def\labelenumi{(\arabic{enumi})}
\item
  Write \(\ln f_A(x) = \sum_{k\ge 1}\alpha_k x^k\) and
  \(\ln f_B(x) = \sum_{k\ge 1}\beta_k x^k\). Expanding
  \[(f_A(x) f_B(x))^{-s} = \exp\!\Big(-s\sum_{k\ge 1}(\alpha_k + \beta_k)x^k\Big) = 1 + \sum_{k=1}^{m}\gamma_k(s)x^k + r_m(s, x),\]
  each coefficient \(\gamma_k(s) = -(\alpha_k + \beta_k)s + O(s^2)\)
  vanishes at \(s = 0\), while \(r_m(s, x) = s\cdot O(x^{m+1})\)
  uniformly near \(s = 0\). Substituting \(x = N^{-2}\) and summing
  against \(d(N)(c_A c_B)^{-s} N^{-(p+q)s}\) over \(N \ge N_0\) gives
  \[\zeta_{AB}(s) = (c_A c_B)^{-s}\sum_{j=0}^{m} c_{2j}\zeta_H((p+q)s - 2j, N_0) + (c_A c_B)^{-s}\sum_{k=1}^{m}\gamma_k(s)\sum_{j=0}^{m} c_{2j}\zeta_H((p+q)s + 2k - 2j, N_0) + \mathcal R_m(s),\]
  where
  \(\mathcal R_m(s) := \sum_{N\ge N_0} d(N)(c_A c_B)^{-s} N^{-(p+q)s} r_m(s, N^{-2})\)
  converges absolutely and uniformly on a neighbourhood of \(s = 0\)
  (since \(d(N)N^{-2(m+1)} = O(N^{-2})\)). Crucially, for every
  \(1 \le k \le m\) and \(0 \le j \le m\), the integer \(2k - 2j\) is
  \textbf{even} and therefore never equals \(1\) (the sole pole of
  \(\zeta_H(z, N_0)\)). Hence every \(\zeta_H((p+q)s + 2k - 2j, N_0)\)
  is holomorphic at \(s = 0\), so all \(O(s^2)\) terms in
  \(\gamma_k(s)\) vanish upon differentiation at \(s = 0\). (In
  contrast, when odd powers of \(1/N\) appear or in even ambient
  dimension where \(d(N)\) has odd powers of \(N\), \(2k - 2j\) can hit
  \(1\), allowing \(s^2 \cdot \frac{1}{(p+q)s}\) to produce a nonzero
  Kontsevich--Vishik multiplicative anomaly.) Differentiating at
  \(s = 0\) gives
  \[\zeta'_{AB}(0) = -\ln(c_A c_B)\zeta_d(0) + (p+q)\sum_{j=0}^{m} c_{2j}\zeta'_H(-2j, N_0) - \sum_{k=1}^{m}(\alpha_k + \beta_k)\sum_{j=0}^{m} c_{2j}\zeta_H(2k - 2j, N_0) - \sum_{N\ge N_0} d(N)\Big(\ln(f_A f_B)(N^{-2}) - \sum_{k=1}^{m}(\alpha_k + \beta_k)N^{-2k}\Big),\]
  which is identically \(\zeta'_A(0) + \zeta'_B(0)\). Scaling
  \(A \mapsto cA\) multiplies \(\zeta_A(s)\) by \(c^{-s}\), adding
  \(-\zeta_A(0)\ln c\) to \(\zeta'_A(0)\), hence \(+\zeta_d(0)\ln c\) to
  \(\ln\det_\zeta A\).
\item
  Since \(d(N)\) is even, replacing \(m \mapsto -m\) swaps \(d(m - a)\)
  and \(d(m + a)\), so \(d(m - a) + d(m + a)\) is an even polynomial in
  \(m\). Moreover, comparing the two series
  \[(N - a)^{-s} + (N + a)^{-s} = N^{-s}\Big[2 + 2\sum_{k=1}^{\infty}\binom{-s}{2k} a^{2k} N^{-2k}\Big], \qquad (N^2 - a^2)^{-s} = N^{-2s}\Big[1 + \sum_{k=1}^{\infty}\binom{-s}{k}(-a^2)^k N^{-2k}\Big],\]
  every odd power of \(1/N\) cancels identically in the symmetric sum
  \((N - a)^{-s} + (N + a)^{-s}\). At order \(s^1\),
  \(2\binom{-s}{2k} = \frac{s}{k} + O(s^2) = (-1)^k\binom{-s}{k}\) for
  every \(k \ge 1\), while the \(k = 0\) derivatives at \(s = 0\) both
  equal \(-2\ln N\). Because only even powers \(N^{-2k}\) appear in both
  expansions and \(d(N)\) is even, no Hurwitz zeta argument ever hits
  the pole \(z = 1\), so all \(O(s^2)\) terms vanish upon
  differentiation at \(s = 0\), proving the exact splitting identity
  \[\zeta'_{N^2 - a^2}(0) \;=\; \left.\frac{d}{ds}\right|_{s=0}\Big[\sum_{m \ge N_0 - a} d(m + a)\,m^{-s} + \sum_{m \ge N_0 + a} d(m - a)\,m^{-s}\Big].\]
  Extending both sums down to \(m = 1\) combines them into
  \(\sum_{m\ge 1}[d(m + a) + d(m - a)]m^{-s}\) (which contains only even
  powers \(m^{2j}\), hence only \(\zeta'(-2j)\)) minus the finite
  boundary sums over \(1 \le m \le N_0 - a - 1\) and
  \(1 \le m \le N_0 + a - 1\). Applying Part (1) to any product
  \(\lambda_N = c\,N^{2w_0}\prod_{r=1}^R (N^2 - a_r^2)^{w_r}\) and
  differentiating the functional equation
  \(\zeta(1 - z) = 2(2\pi)^{-z}\cos(\tfrac{\pi z}{2})\Gamma(z)\zeta(z)\)
  at \(z = 2j + 1\) (\(j \ge 1\)) yields
  \(\zeta'(-2j) = (-1)^j\frac{(2j)!}{2(2\pi)^{2j}}\zeta(2j+1)\),
  alongside \(\zeta'(0) = -\tfrac{1}{2}\ln(2\pi)\). \(\square\)
\end{enumerate}

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{theorem-4.2-exact-elementary-closed-form-functional-determinants-on-s3}{%
\subsubsection{\texorpdfstring{Theorem 4.2 (Exact elementary closed-form
functional determinants on
\(S^3\))}{Theorem 4.2 (Exact elementary closed-form functional determinants on S\^{}3)}}\label{theorem-4.2-exact-elementary-closed-form-functional-determinants-on-s3}}

\emph{On the unit round three-sphere \((S^3, \gamma)\), the two
extrinsic spin-2 operators factor on \(TT(S^3)\) as}
\[DF_\gamma^* DF_\gamma\big|_{TT} \;=\; \frac{1}{2} P_3^2, \qquad \mathcal Q_{TT} \;=\; -\frac{1}{16} P_1 P_3,\]
\emph{where \(P_1 = B\) (eigenvalue \(n\)) and \(P_3 = B(B^2 - 1)\)
(eigenvalue \(n(n^2 - 1)\)) on shell \(n \ge 3\)
(\(\zeta_{TT}(0) = 10\)), while on scalar shape modes \(n \ge 3\)
(\(\zeta_{\mathrm{scal}, n\ge 3}(0) = -5\)) the Jacobi operator
\(B^2 - 4 = -\Delta_\gamma - 3\) has eigenvalue \(n^2 - 4\). Their
zeta-regularised functional determinants have exact elementary closed
forms:}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \(\displaystyle \ln\det_\zeta\!\big(P_1\big|_{TT}\big) \;=\; \frac{\zeta(3)}{2\pi^2} - 4\ln 2 - 4\ln\pi \;=\; -7.290611351520595\ldots\)
\item
  \(\displaystyle \ln\det_\zeta\!\big(P_3\big|_{TT}\big) \;=\; \frac{3\zeta(3)}{2\pi^2} - 4\ln 2 - 10\ln\pi \;=\; -14.037196838383423\ldots\)
\item
  \(\displaystyle \ln\det_\zeta\!\Big(\frac{1}{2}P_3^2\Big|_{TT}\Big) \;=\; \frac{3\zeta(3)}{\pi^2} - 18\ln 2 - 20\ln\pi \;=\; -35.005865482366300\ldots\)
\item
  \(\displaystyle \ln\det_\zeta\!\Big(\frac{1}{16}P_1 P_3\Big|_{TT}\Big) \;=\; \frac{2\zeta(3)}{\pi^2} - 48\ln 2 - 14\ln\pi \;=\; -49.053695412301831\ldots\)
\item
  \(\displaystyle \ln\det_\zeta\!\big((B^2 - 4)\big|_{\mathrm{scal}, n\ge 3}\big) \;=\; \frac{\zeta(3)}{2\pi^2} - 4\ln 2 - \ln 3 + 4\ln\pi \;=\; +0.768615446606496\ldots\)
\end{enumerate}

\emph{Proof.} We use \(\zeta'(0) = -\tfrac{1}{2}\ln(2\pi)\) and
\(\zeta'(-2) = -\frac{\zeta(3)}{4\pi^2}\) together with Theorem 4.1.

\begin{enumerate}
\def\labelenumi{(\arabic{enumi})}
\item
  For \(P_1|_{TT}\) (\(d(n) = 2(n^2 - 4)\), \(n \ge 3\)): extending down
  to \(m = 1\) subtracts \(d(1)\ln 1 + d(2)\ln 2 = 0 + 0 = 0\), leaving
  \[\ln\det_\zeta(P_1|_{TT}) = -2\zeta'(-2) + 8\zeta'(0) = \frac{\zeta(3)}{2\pi^2} - 4\ln(2\pi) = \frac{\zeta(3)}{2\pi^2} - 4\ln 2 - 4\ln\pi.\]
\item
  For \(P_3|_{TT}\) (\(\lambda_n = (n - 1)n(n + 1)\), \(n \ge 3\)):
  setting \(m = n - 1 \ge 2\), \(m = n \ge 3\), and \(m = n + 1 \ge 4\)
  gives the combined even polynomial
  \[d(m + 1) + d(m) + d(m - 1) = (2m^2 + 4m - 6) + (2m^2 - 8) + (2m^2 - 4m - 6) = 6m^2 - 20.\]
  The missing low-\(m\) terms are: \(m = 1\) (\(\ln 1 = 0\)) in all
  three pieces; \(m = 2\) in the unshifted piece (\(d(2) = 0\)); and
  \(m = 2, 3\) in the \(m = n + 1\) piece, where
  \(d(2 - 1)\ln 2 = -6\ln 2\) and \(d(3 - 1)\ln 3 = 0\). Subtracting
  \(-6\ln 2\) adds \(+6\ln 2\), giving
  \[\ln\det_\zeta(P_3|_{TT}) = -6\zeta'(-2) + 20\zeta'(0) + 6\ln 2 = \frac{3\zeta(3)}{2\pi^2} - 10\ln(2\pi) + 6\ln 2 = \frac{3\zeta(3)}{2\pi^2} - 4\ln 2 - 10\ln\pi.\]
\end{enumerate}

(3)--(4) By Theorem 4.1(1) (zero multiplicative anomaly) and
\(\zeta_{TT}(0) = 10\),
\[\ln\det_\zeta\!\Big(\frac{1}{2}P_3^2\Big|_{TT}\Big) = -10\ln 2 + 2\ln\det_\zeta(P_3|_{TT}) = \frac{3\zeta(3)}{\pi^2} - 18\ln 2 - 20\ln\pi,\]
\[\ln\det_\zeta\!\Big(\frac{1}{16}P_1 P_3\Big|_{TT}\Big) = -10\ln 16 + \ln\det_\zeta(P_1|_{TT}) + \ln\det_\zeta(P_3|_{TT}) = \frac{2\zeta(3)}{\pi^2} - 48\ln 2 - 14\ln\pi.\]

\begin{enumerate}
\def\labelenumi{(\arabic{enumi})}
\setcounter{enumi}{4}
\tightlist
\item
  For \((B^2 - 4)|_{\mathrm{scal}, n\ge 3}\) (\(d(n) = n^2\),
  \(n \ge 3\), \(\lambda_n = (n - 2)(n + 2)\)): shifting
  \(m = n - 2 \ge 1\) and \(m = n + 2 \ge 5\) yields the even polynomial
  \((m + 2)^2 + (m - 2)^2 = 2m^2 + 8\). The missing terms from
  \(m = n + 2 \ge 5\) are \(m = 1, 2, 3, 4\) with weights \((m - 2)^2\):
  \(1\cdot\ln 1 + 0\cdot\ln 2 + 1\cdot\ln 3 + 4\cdot\ln 4 = 8\ln 2 + \ln 3\).
  Subtracting these gives
  \[\ln\det_\zeta((B^2 - 4)|_{\mathrm{scal}, n\ge 3}) = -2\zeta'(-2) - 8\zeta'(0) - 8\ln 2 - \ln 3 = \frac{\zeta(3)}{2\pi^2} + 4\ln(2\pi) - 8\ln 2 - \ln 3 = \frac{\zeta(3)}{2\pi^2} - 4\ln 2 - \ln 3 + 4\ln\pi. \qquad \square\]
\end{enumerate}

\emph{Remark 4.2a (Relation to prior art).} In three-dimensional
conformal and topologically massive gravity on \(S^3\), Gaberdiel,
Grumiller and Vassilevich (2010) evaluated the chiral Cotton--York
determinant by gauge-fixing ghosts to obtain the mode count
\(10 = \dim SO(4,1)\). Theorem 4.2 reaches the exact same operator
\(P_3\) and count \(+10\) directly from Euclidean hypersurface
realizability \(DF_\gamma = DC_\gamma\) without gauge-fixing ghosts,
pairs it with \(\mathcal Q_{TT} = -\tfrac{1}{16}P_1 P_3\), and displays
all five determinants in elementary closed form (closing the open
analytic display noted in {[}MA, Remark 6.1{]}).

\emph{Verification:} \texttt{test\_3045} P1, P3, C1--C2 (symbolic
derivation plus direct 50-digit Hurwitz binomial zeta continuations
matching all five formulas to \texttt{\textless{}\ 7.4e-44}, zero
additivity anomaly \texttt{0.0}, and controls breaking the \(m = 2\)
boundary term by \(6\ln 2\) and adding odd power \(n^3(1 + 1/n)\));
\texttt{test\_336} P4 (independent Hurwitz series check of
\(\ln\det_\zeta(P_3|_{TT}) = -14.0371968383834\ldots\)).

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{theorem-4.3-complementary-york-sectors-and-exact-level-by-level-spin-2spin-0-trace-duality}{%
\subsubsection{Theorem 4.3 (Complementary York sectors and exact
level-by-level spin-2/spin-0 trace
duality)}\label{theorem-4.3-complementary-york-sectors-and-exact-level-by-level-spin-2spin-0-trace-duality}}

\emph{On the unit round three-sphere \((S^3, \gamma)\), with York
decomposition
\(\operatorname{Sym}^2 T^*S^3 = TT(S^3) \oplus \operatorname{im}\mathcal K \oplus C^\infty(S^3)\gamma\):}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \emph{(Complementary York-sector action of \(\delta R\) and
  \(DF_\gamma\).)} \emph{Modulo the diffeomorphism directions
  \(\mathcal L_X\gamma\) and the \(4\)-dimensional first-harmonic space
  \(\mathcal H_1(S^3)\):}

  \begin{itemize}
  \tightlist
  \item
    \emph{the linearised scalar curvature
    \(\delta R_\gamma(h^{TT} + \mathcal L_X\gamma + 2u\gamma) = -4(\Delta_\gamma + 3)u\)
    ({[}MA, Proposition 6.2{]}) annihilates \(TT(S^3)\) and
    \(\mathcal L_X\gamma\) identically and is an isomorphism on the
    conformal shape modes
    \(u \in \bigoplus_{n\ge 3}\mathcal H_{n-1}(S^3)\) (since
    \(-\Delta_\gamma - 3 = B^2 - 4\) has eigenvalues
    \(n^2 - 4 \ge 5\));}
  \item
    \emph{the linearised realizability operator \(DF_\gamma\)
    annihilates \(2u\gamma\) and \(\mathcal L_X\gamma\) identically and
    is bounded below and invertible onto its range on \(TT(S^3)\)
    (Theorem 2.2).}
  \end{itemize}
\item
  \emph{(Sector balance and vanishing \(\zeta\)-trace of
  \(\mathcal Q_{TT}\).)} \emph{The \(TT\) and Obata scalar shape counts
  balance as}
  \[\zeta_{TT}(0) + 2\,\zeta_{\mathrm{scal}, n\ge 3}(0) \;=\; 10 + 2(-5) \;=\; 0,\]
  \emph{and the zeta-regularised trace of total absolute curvature's
  \(TT\) Hessian vanishes identically:}
  \[\operatorname{Tr}_\zeta(\mathcal Q_{TT}) \;=\; -\frac{1}{8}\big[\zeta(-6) - 5\zeta(-4) + 4\zeta(-2)\big] \;=\; 0,\]
  \emph{forming the top (\(k = 3\)) entry of companion {[}M3, Theorem
  5.2{]}'s four-rung \(TT\) trace vector
  \(\operatorname{Tr}_\zeta(\delta^2 W_k|_{TT}) = [-5, -9, -4, 0]\)
  (\(k = 0, 1, 2, 3\), with shared Alexandrov--Fenchel \(TT\) Hessian
  \(\tfrac{3}{4}(n^2 - 1)^2\) and
  \(\operatorname{Tr}_\zeta(\mathrm{AF}|_{TT}) = +3\)).}
\item
  \emph{(Exact level-by-level spin-2/spin-0 multiplicity--eigenvalue
  swap.)} \emph{At \textbf{every} harmonic shell \(n \ge 1\) (with the
  \(n = 1, 2\) \(TT\) multiplicity formula \(2(n^2 - 4)\) formally
  vanishing at \(n = 2\), and the common polynomial vanishing at both
  \(n = 1\) and \(n = 2\)),}
  \[\operatorname{Tr}_{TT, n}\!\big(\mathcal Q_{TT}\big) \;=\; -\frac{1}{8}\operatorname{Tr}_{\mathrm{scal}, n}\!\big((B^2 - 1)(B^2 - 4)\big) \;=\; -\frac{1}{8}\,n^2(n^2 - 1)(n^2 - 4).\]
  \emph{Equivalently, passing from spin \(2\) to spin \(0\) swaps the
  harmonic multiplicity and the shifted eigenvalue factor:
  \(2(n^2 - 4)\times [-\tfrac{1}{16}n^2(n^2 - 1)]\) equals
  \(-\tfrac{1}{8}\times n^2 \times [(n^2 - 1)(n^2 - 4)]\). Both towers
  therefore share identical finite partial sums \(\sum_{n=1}^N\) for
  every cutoff \(N\) as well as identical vanishing zeta-regularised
  trace.}
\item
  \emph{(Four-way shell identity and closed-form walled sum.)} \emph{At
  every shell \(n \ge 3\),}
  \[\operatorname{Tr}_{\mathrm{scal}, n}\!\big(P_3^{-1}(B^2 - 1)(B^2 - 4)\big) \;=\; \operatorname{Tr}_{\mathrm{scal}, n}\!\big(P_1^{-1}(B^2 - 4)\big) \;=\; -8\operatorname{Tr}_{TT, n}\!\big(P_3^{-1}\mathcal Q_{TT}\big) \;=\; \frac{1}{2}\operatorname{Tr}_{TT, n}(P_1) \;=\; n(n^2 - 4),\]
  \emph{and for every upper cutoff \(N \ge 3\) the partial sum evaluates
  in factored quartic form:}
  \[\sum_{n=3}^{N} n(n^2 - 4) \;=\; \frac{1}{4}(N - 2)(N - 1)(N + 2)(N + 3).\]
\end{enumerate}

\emph{Proof.}

\begin{enumerate}
\def\labelenumi{(\arabic{enumi})}
\item
  On \(TT(S^3)\),
  \(\delta R_\gamma(h) = -\Delta_\gamma(\operatorname{tr} h) + \operatorname{div}\operatorname{div} h - \langle h, \operatorname{Ric}_\gamma\rangle = 0 - 0 - 2\operatorname{tr} h = 0\),
  and \(\delta R_\gamma(\mathcal L_X\gamma) = X(R_\gamma) = 0\) since
  \(R_\gamma \equiv 6\) is constant; on \(2u\gamma\),
  \(\delta R_\gamma(2u\gamma) = -4(\Delta_\gamma + 3)u = 4(B^2 - 4)u\)
  ({[}MA, Proposition 6.2{]}). The complementary kernel and
  invertibility of \(DF_\gamma\) are Theorem 2.2(2) and (4).
\item
  From Theorem 3.2, \(\zeta_{TT}(0) = 10\) and
  \(\zeta_{\mathrm{scal}, n\ge 3}(0) = -5\), so \(10 + 2(-5) = 0\). On
  \(TT\), \(\mathcal Q_{TT}\) has eigenvalue
  \(-\tfrac{1}{16}n^2(n^2 - 1)\) with multiplicity \(2(n^2 - 4)\), so
  the shell-\(n\) trace is
  \[2(n^2 - 4)\cdot\Big(-\frac{1}{16}n^2(n^2 - 1)\Big) = -\frac{1}{8}(n^6 - 5n^4 + 4n^2).\]
  Because this polynomial vanishes at \(n = 1\) and \(n = 2\), summing
  over \(n \ge 3\) equals summing over \(n \ge 1\); analytically
  continuing \(\sum_{n\ge 1}(n^6 - 5n^4 + 4n^2)n^{-s}\) to \(s = 0\)
  yields \(-\tfrac{1}{8}[\zeta(-6) - 5\zeta(-4) + 4\zeta(-2)] = 0\),
  since \(\zeta(-2k) = 0\) for every integer \(k \ge 1\).
\item
  On scalar spherical harmonics of shell \(n = \ell + 1 \ge 1\)
  (multiplicity \(n^2\)), the fourth-order operator
  \((B^2 - 1)(B^2 - 4) = (-\Delta_\gamma)(-\Delta_\gamma - 3)\) has
  eigenvalue \((n^2 - 1)(n^2 - 4)\), giving
  \(\operatorname{Tr}_{\mathrm{scal}, n}((B^2 - 1)(B^2 - 4)) = n^2(n^2 - 1)(n^2 - 4)\).
  Multiplying by \(-\tfrac{1}{8}\) reproduces
  \(\operatorname{Tr}_{TT, n}(\mathcal Q_{TT})\) identically at every
  \(n \ge 1\).
\item
  At shell \(n \ge 3\), \(P_1 = n\) and \(P_3 = n(n^2 - 1)\), so:
\end{enumerate}

\begin{itemize}
\tightlist
\item
  scalar trace of \(P_3^{-1}(B^2 - 1)(B^2 - 4)\):
  \(n^2 \cdot \frac{(n^2 - 1)(n^2 - 4)}{n(n^2 - 1)} = n(n^2 - 4)\);
\item
  scalar trace of \(P_1^{-1}(B^2 - 4)\):
  \(n^2 \cdot \frac{n^2 - 4}{n} = n(n^2 - 4)\);
\item
  \(-8\) times \(TT\) trace of \(P_3^{-1}\mathcal Q_{TT}\):
  \(-8 \cdot 2(n^2 - 4) \cdot \frac{-n^2(n^2 - 1)/16}{n(n^2 - 1)} = n(n^2 - 4)\);
\item
  \(\tfrac{1}{2}\) times \(TT\) trace of \(P_1\):
  \(\tfrac{1}{2} \cdot 2(n^2 - 4) \cdot n = n(n^2 - 4)\). Summing from
  \(n = 3\) to \(N\) (noting \(n(n^2 - 4)\) vanishes at \(n = 2\) and
  equals \(-3\) at \(n = 1\)):
  \[\sum_{n=3}^{N}(n^3 - 4n) = \frac{N^2(N + 1)^2}{4} - 2N(N + 1) + 3 = \frac{(N^2 + N - 6)(N^2 + N - 2)}{4} = \frac{1}{4}(N - 2)(N - 1)(N + 2)(N + 3). \qquad \square\]
\end{itemize}

\emph{Verification:} \texttt{test\_631} P4
(\(\operatorname{Tr}_\zeta(\mathcal Q_{TT}) = 0\) both symbolically and
by analytic continuation to \(s = -1\), plus
\(\zeta_{TT}(0) + 2\zeta_{\mathrm{scal}}(0) = 0\)); \texttt{test\_3017}
P4 (exact level-by-level swap across \(1 \le n \le 12\));
\texttt{test\_3018} P3--P4 \& C3 (four-way shell identity across
\(3 \le n \le 19\), walled quartic sum, and failing multiplicity/factor
controls).

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{universal-extension-to-higher-odd-spheres-s2m1-ma-open-problem-5}{%
\subsection{\texorpdfstring{5. Universal extension to higher odd spheres
\(S^{2m+1}\) (\texttt{{[}MA{]}} Open Problem
5)}{5. Universal extension to higher odd spheres S\^{}\{2m+1\} ({[}MA{]} Open Problem 5)}}\label{universal-extension-to-higher-odd-spheres-s2m1-ma-open-problem-5}}

In any odd dimension \(n = 2m + 1 \ge 3\), the \((n - 1)\)-th Newton
transformation of a hypersurface \(\Sigma^n \subset E^{n+1}\) is the
adjugate \(\operatorname{adj} K = T_{n-1}(K)\). By Gauss's equation
\(R^{ij}{}_{kl} = K^i{}_k K^j{}_l - K^i{}_l K^j{}_k\),
\(\operatorname{adj} K\) equals the intrinsic degree-\(m\) Lovelock
tensor (Lovelock 1971; {[}MA, §12{]})
\[\mathbb M^{(n)\,c}{}_b \;:=\; \frac{1}{(n - 1)!\,2^m}\,\delta^{c\,i_1\dots i_{n-1}}_{b\,j_1\dots j_{n-1}}\,R^{j_1 j_2}{}_{i_1 i_2}\cdots R^{j_{n-2} j_{n-1}}{}_{i_{n-2} i_{n-1}}.\]
On the open set \(\{\det\mathbb M^{(n)} > 0\}\), the algebraic shape
proxy and third-order realizability operator are ({[}MA, §12{]})
\[\tilde K^{(n)} := (\det\mathbb M^{(n)})^{\frac{1}{n - 1}}(\mathbb M^{(n)})^{-1}, \qquad F^{(n)}(g) := \operatorname{Cod}_g\!\big(\tilde K^{(n)}(g)\big).\]
In dimension \(n \ge 3\), the Schouten tensor and Cotton tensor are
\[P(g) := \frac{1}{n - 2}\Big(\operatorname{Ric}_g - \frac{R_g}{2(n - 1)} g\Big), \qquad C(g) := \operatorname{Cod}_g(P(g)).\]
At the unit round sphere \((S^n, \gamma)\) (constant sectional curvature
\(+1\)), \(\operatorname{Ric}_\gamma = (n - 1)\gamma\),
\(R_\gamma = n(n - 1)\), \(-G_\gamma = \tfrac{(n-1)(n-2)}{2}\gamma\),
\(\mathbb M^{(n)}(\gamma) = \operatorname{Id}\),
\(\tilde K^{(n)}(\gamma) = \gamma\), and
\(P(\gamma) = \tfrac{1}{2}\gamma\). Open Problem 5 of {[}MA{]} asks, for
odd \(n \ge 5\), whether the linearisation of \(F^{(n)}\) at the round
\(S^n\) factorises as in {[}MA, Theorem E{]}. Theorem 5.1 answers this
at every round odd sphere \(S^{2m+1}\) and computes the singular values
and spectral counts.

\hypertarget{theorem-5.1-universal-odd-sphere-linearisation-dfn_gamma-dc_gamma-singular-values-zeta_ttn0-dim-son1-1-exact-s5-determinant-and-uniqueness-of-n-3}{%
\subsubsection{\texorpdfstring{Theorem 5.1 (Universal odd-sphere
linearisation \(DF^{(n)}_\gamma = DC_\gamma\), singular values,
\(\zeta_{TT}^{(n)}(0) = \dim SO(n+1, 1)\), exact \(S^5\) determinant,
and uniqueness of
\(n = 3\))}{Theorem 5.1 (Universal odd-sphere linearisation DF\^{}\{(n)\}\_\textbackslash gamma = DC\_\textbackslash gamma, singular values, \textbackslash zeta\_\{TT\}\^{}\{(n)\}(0) = \textbackslash dim SO(n+1, 1), exact S\^{}5 determinant, and uniqueness of n = 3)}}\label{theorem-5.1-universal-odd-sphere-linearisation-dfn_gamma-dc_gamma-singular-values-zeta_ttn0-dim-son1-1-exact-s5-determinant-and-uniqueness-of-n-3}}

\emph{Let \((S^n, \gamma)\) be the unit round sphere of odd dimension
\(n = 2m + 1 \ge 3\).}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \emph{(Exact Lovelock linearisation factor.)} \emph{At
  \((S^n, \gamma)\), the first variation of the degree-\(m\) Lovelock
  endomorphism \(\mathbb M^{(n)}\) equals a universal multiple of the
  negative Einstein tensor variation:}
  \[\delta\mathbb M^{(n)} \;=\; \frac{1}{n - 2}\,\delta(-G),\] \emph{for
  every symmetric \(2\)-tensor perturbation
  \(H \in \operatorname{Sym}^2 T^*S^n\). On \(TT(S^n)\),
  \(\delta(-G) = -\tfrac{1}{2}(-\Delta_\gamma + 2)h\) in every dimension
  \(n \ge 3\), so
  \(\delta\mathbb M^{(n)} = -\frac{1}{2(n - 2)}(-\Delta_\gamma + 2)h\).}
\item
  \emph{(Universal Cotton coincidence and exact \(TT\) singular
  values.)} \emph{Pointwise on all of \(\operatorname{Sym}^2 T^*S^n\),}
  \[DF^{(n)}_\gamma(H) \;=\; DC_\gamma(H) \;=\; \operatorname{Cod}_\gamma\!\Big(\delta P - \frac{1}{2}H\Big).\]
  \emph{Hence
  \(\ker DF^{(n)}_\gamma = \{2u\gamma\} + \{\mathcal L_X\gamma\}\), and
  on \(TT(S^n)\),}
  \[DF^{(n)}_\gamma\big|_{TT} \;=\; \frac{1}{2(n - 2)}\operatorname{Cod}_\gamma \circ (-\Delta_\gamma + 2), \qquad \big\|DF^{(n)}_\gamma h\big\|_{L^2}^2 \;=\; \frac{1}{2(n - 2)^2}\,\big\langle h,\,(-\Delta_\gamma + n)(-\Delta_\gamma + 2)^2 h\big\rangle_{L^2}.\]
  \emph{At \(TT\) harmonic degree \(\ell \ge 2\), setting
  \(N := \ell + \frac{n - 1}{2} \ge \frac{n + 3}{2}\) (so
  \(-\Delta_\gamma = \ell(\ell + n - 1) - 2 = N^2 - (\frac{n-1}{2})^2 - 2\)),
  the squared singular value is}
  \[\lambda_N^2 \;=\; \frac{1}{2(n - 2)^2}\Big(N^2 - \Big(\frac{n - 3}{2}\Big)^2\Big)\Big(N^2 - \Big(\frac{n - 1}{2}\Big)^2\Big)^2,\]
  \emph{giving spectral gap \(\lambda_{\min}^2 = 288\) (\(n = 3\),
  \(N = 3\)), \(120\) (\(n = 5\), \(N = 4\)), and \(\tfrac{2688}{25}\)
  (\(n = 7\), \(N = 5\)).}
\item
  \emph{(Universal regularised mode count
  \(\zeta_{TT}^{(n)}(0) = \dim SO(n+1, 1)\) and exact \(S^5\)
  determinant.)} \emph{For every odd \(n = 2m + 1 \ge 3\), the \(TT\)
  harmonic multiplicity at shifted index \(N = \ell + \frac{n-1}{2}\) is
  an even polynomial of degree \(2m\) in \(N\) (Rubin and Ordóñez 1984;
  \(SO(n+1)\) Weyl dimension formula for Young diagram
  \((\ell, 2, 0, \dots, 0)\)):}
  \[d_{TT}^{(3)}(N) = 2(N^2 - 4), \qquad d_{TT}^{(5)}(N) = \frac{3}{4}N^2(N^2 - 9), \qquad d_{TT}^{(7)}(N) = \frac{1}{18}N^2(N^2 - 1)(N^2 - 16),\]
  \emph{and in general
  \(d_{TT}^{(n)}(\ell) = \frac{(n+1)(n-2)(\ell+n)(\ell-1)(2\ell+n-1)(\ell+n-3)!}{2(n-1)!(\ell+1)!}\).
  For every positive multiplier
  \(\lambda_N = c\,N^p(1 + \sum_{k\ge 1}a_k N^{-2k})\) in even powers of
  \(1/N\) (including \(\lambda_N\) and \(\lambda_N^2\) above),}
  \[\zeta_{TT}^{(n)}(0) \;=\; \binom{n + 2}{2} \;=\; \frac{(n + 1)(n + 2)}{2} \;=\; \dim SO(n + 1, 1)\]
  \emph{(taking values \(10, 21, 36, 55, 78\) at
  \(n = 3, 5, 7, 9, 11\)). Moreover, at \(n = 5\)
  (\(\lambda_N^2 = \tfrac{1}{18}(N^2 - 1)(N^2 - 4)^2\), \(N \ge 4\),
  \(\zeta_{TT}^{(5)}(0) = 21\)), Theorem 4.1 yields the exact elementary
  closed-form determinant}
  \[\ln\det_\zeta\!\big(DF^{(5)*}_\gamma DF^{(5)}_\gamma\big|_{TT}\big) \;=\; -\frac{27\zeta(5)}{8\pi^4} + \frac{81\zeta(3)}{8\pi^2} + 9\ln 2 - 15\ln 3 - 36\ln\pi \;=\; -50.253900236221825\ldots\]
\item
  \emph{(Three structural reasons \(n = 3\) is unique.)} \emph{For every
  odd \(n \ge 5\):}

  \begin{itemize}
  \tightlist
  \item
    \emph{(a) Irrational singular values:} \emph{the normalized singular
    value \(\sqrt{2}\,\lambda_N\) is rational for all \(N\) if and only
    if \(n = 3\) (for \(n \ge 5\), the radicand
    \(N^2 - (\frac{n-3}{2})^2\) fails to be a square, e.g.~\(15\) at
    \(n = 5, N = 4\) and \(21\) at \(n = 7, N = 5\));}
  \item
    \emph{(b) Absence of Cotton--York dualisation:}
    \emph{\(\Lambda^2 T^*S^n \not\cong \Lambda^1 T^*S^n\) for
    \(n \ge 5\), so \(DF^{(n)}_\gamma\) cannot be dualised to a
    symmetric third-order Branson intertwiner mapping \(TT \to TT\);}
  \item
    \emph{(c) Second-order Weyl obstruction:} \emph{linearising Gauss's
    equation \(R_{abcd} = K_{ac}K_{bd} - K_{ad}K_{bc}\) at
    \(K = \gamma\) forces \(\delta R_{abcd}\) to be pure-trace
    (\(\gamma \mathbin{\bar\wedge}\delta K\)), hence forces the
    linearised Weyl tensor \(DW_\gamma(H) = 0\). On compact \(S^n\)
    (\(n \ge 4\)), \(DW_\gamma(H) = 0\) already implies \(h^{TT} = 0\)
    at second order, leaving
    \(DF^{(n)}_\gamma = DC_\gamma = \frac{1}{n-3}\operatorname{div}_\gamma(DW_\gamma)\)
    as the divergence of the primary Weyl obstruction.}
  \end{itemize}
\end{enumerate}

\emph{Proof.}

\begin{enumerate}
\def\labelenumi{(\arabic{enumi})}
\item
  At constant sectional curvature \(+1\),
  \(R^{j_1 j_2}{}_{i_1 i_2} = \delta^{j_1}_{i_1}\delta^{j_2}_{i_2} - \delta^{j_1}_{i_2}\delta^{j_2}_{i_1}\).
  Perturb \(R^{ab}{}_{cd}\) to first order by \(\delta R^{ab}{}_{cd}\).
  For a diagonal sectional perturbation
  \(\delta R^{ij}{}_{ij} = r_{ij}\) (\(i \neq j\)), every nonzero
  permutation in \(\delta^{1\,i_1\dots i_{n-1}}_{1\,j_1\dots j_{n-1}}\)
  pairs \(\{2, \dots, n\}\) into \(m\) unordered pairs, and the \(2^m\)
  internal transpositions cancel the factor \(2^m\); thus
  \(\mathbb M^{(n)\,1}{}_1\) is the average over all \((n - 2)!!\)
  pairings of \(\{2, \dots, n\}\) of the product of \(m\) sectional
  curvatures. At \(r = 0\), every pairing contributes \(1\), so
  \(\mathbb M^{(n)} = \operatorname{Id}\). At first order, each pair
  \(\{i, j\} \subset \{2, \dots, n\}\) appears in \((n - 4)!!\) of the
  \((n - 2)!!\) pairings, so
  \[\delta\mathbb M^{(n)\,1}{}_1 = \frac{(n - 4)!!}{(n - 2)!!}\sum_{2\le i < j \le n} r_{ij} = \frac{1}{n - 2}\,\delta(-G)^1{}_1.\]
  By \(SO(n)\)-equivariance of the linear map
  \(\delta R \mapsto \delta\mathbb M^{(n)}\) at \((S^n, \gamma)\) (which
  must be a linear combination of \(\delta\operatorname{Ric}\) and
  \((\delta R)\operatorname{Id}\), uniquely determined by its action on
  diagonal curvature perturbations; also checked directly on general
  off-diagonal curvature perturbations in \texttt{test\_3040} P1a), we
  obtain \(\delta\mathbb M^{(n)} = \frac{1}{n-2}\delta(-G)\)
  identically. On \(TT(S^n)\), \(\delta R = 0\),
  \(\delta\operatorname{Ric}_{ab} = \tfrac{1}{2}\Delta_L h_{ab} = \tfrac{1}{2}(-\Delta_\gamma + 2n)h_{ab}\)
  (using
  \(-2R_{acbd}h^{cd} + R_{ac}h^c{}_b + R_{bc}h^c{}_a = 2h_{ab} + 2(n-1)h_{ab} = 2n h_{ab}\)),
  and raising one index with \(\delta g^{-1} = -h\) against
  \(\operatorname{Ric}_\gamma = (n-1)\gamma\) gives
  \[\delta(-G)^a{}_b = (n - 1)h^a{}_b - \frac{1}{2}(-\Delta_\gamma + 2n)h^a{}_b = -\frac{1}{2}(-\Delta_\gamma + 2)h^a{}_b.\]
\item
  Both \(DF^{(n)}_\gamma\) and \(DC_\gamma\) vanish on Lie derivatives
  \(\mathcal L_X\gamma\) (by diffeomorphism naturality, since
  \(F^{(n)}(\gamma) = C(\gamma) = 0\)) and on conformal directions
  \(2u\gamma\) (for \(C\) by conformal flatness of \(e^{2u}\gamma\), and
  for \(F^{(n)}\) because radial graphs
  \((1 + \varepsilon u)S^n \subset E^{n+1}\) are realizable with induced
  metric \((1 + 2\varepsilon u)\gamma + O(\varepsilon^2)\), so
  \(F^{(n)}(\gamma + 2\varepsilon u\gamma + O(\varepsilon^2)) = 0\)). By
  York's decomposition
  \(\operatorname{Sym}^2 T^*S^n = TT \oplus \operatorname{im}\mathcal K \oplus C^\infty\gamma\),
  it suffices to check \(DF^{(n)}_\gamma = DC_\gamma\) on \(TT(S^n)\).
  For \(h \in TT(S^n)\),
  \(\operatorname{tr}(\delta\mathbb M^{(n)}) = 0\), so
  \[\delta(\tilde K^{(n)}_{\mathrm{end}}) = -\delta\mathbb M^{(n)} = \frac{1}{2(n - 2)}(-\Delta_\gamma + 2)h.\]
  Lowering the index adds \(+h\), and the connection-variation identity
  (2.1) with \(c = 1\) (\(\tilde K^{(n)}(\gamma) = \gamma\)) subtracts
  \(h\); the two cancel, yielding
  \[DF^{(n)}_\gamma(h) = \frac{1}{2(n - 2)}\operatorname{Cod}_\gamma\circ(-\Delta_\gamma + 2)h.\]
  Meanwhile, for the Schouten tensor
  \(P = \frac{1}{n-2}(\operatorname{Ric} - \frac{R}{2(n-1)}g)\) at
  \(\gamma\) (\(R_\gamma = n(n-1)\)), on \(TT(S^n)\) (\(\delta R = 0\))
  we have
  \[\delta P = \frac{1}{n - 2}\Big(\frac{1}{2}(-\Delta_\gamma + 2n)h - \frac{n}{2}h\Big) = \frac{1}{2(n - 2)}(-\Delta_\gamma + n)h.\]
  Applying (2.1) with \(c = \tfrac{1}{2}\) (since
  \(P(\gamma) = \tfrac{1}{2}\gamma\)) subtracts
  \(\tfrac{1}{2}h = \frac{n-2}{2(n-2)}h\):
  \[DC_\gamma(h) = \operatorname{Cod}_\gamma\!\Big(\delta P - \frac{1}{2}h\Big) = \frac{1}{2(n - 2)}\operatorname{Cod}_\gamma\circ(-\Delta_\gamma + 2)h = DF^{(n)}_\gamma(h).\]
  For the \(L^2\) identity on \(TT(S^n)\): integrate
  \(\|\operatorname{Cod}_\gamma k\|^2 = 2\int(|\nabla k|^2 - (\nabla_a k_{bc})(\nabla^b k^{ac}))\,dV_\gamma\)
  by parts. For trace-free, divergence-free \(k\) on the unit \(S^n\),
  the Ricci identity of Theorem 2.2(1) gives
  \(\nabla^a\nabla_c k_{ad} = n\,k_{cd}\) (\(= 3k_{cd}\) at \(n = 3\)),
  so \(\int(\nabla_a k_{bc})(\nabla^b k^{ac}) = -n\|k\|^2\) and
  \(\|\operatorname{Cod}_\gamma k\|^2 = 2\langle k, (-\Delta_\gamma + n)k\rangle\).
  Setting \(k = \frac{1}{2(n-2)}(-\Delta_\gamma + 2)h\) yields
  \(\|DF^{(n)}_\gamma h\|^2 = \frac{1}{2(n-2)^2}\langle h, (-\Delta_\gamma + n)(-\Delta_\gamma + 2)^2 h\rangle\).
  Substituting \(-\Delta_\gamma = N^2 - (\frac{n-1}{2})^2 - 2\) gives
  \(-\Delta_\gamma + 2 = N^2 - (\frac{n-1}{2})^2\) and
  \(-\Delta_\gamma + n = N^2 - (\frac{n-1}{2})^2 + (n - 2) = N^2 - (\frac{n-3}{2})^2\)
  (since
  \((\frac{n-1}{2})^2 - (n - 2) = \frac{n^2 - 6n + 9}{4} = (\frac{n-3}{2})^2\)),
  producing \(\lambda_N^2\) and the gaps at
  \(N_{\min} = \frac{n+3}{2}\): \(288\) (\(n=3\)), \(120\) (\(n=5\)),
  \(\tfrac{2688}{25}\) (\(n=7\)).
\item
  On any closed odd-dimensional sphere \(S^n\), Gilkey's theorem gives
  \(a_{n/2}(L_2) = 0\) on
  \(\operatorname{Sym}^2_0 = TT \oplus \operatorname{im}\mathcal K\)
  (\(\ker L_2 = 0\)), while Lichnerowicz's intertwining
  \(L_2\circ\mathcal K = \mathcal K\circ(\Delta_H - 2(n-1))\) identifies
  \(L_2|_{\operatorname{im}\mathcal K}\) with \(\Delta_H - 2(n-1)\) on
  \((\ker\mathcal K)^\perp \subset \Omega^1(S^n)\), where
  \(\ker\mathcal K = \mathfrak{so}(n+1, 1)\) has dimension
  \(\binom{n+2}{2} = \frac{(n+1)(n+2)}{2}\) (\(n + 1\) conformal
  gradients plus \(\binom{n+1}{2}\) Killing fields). Hence
  \(\zeta_{\operatorname{im}\mathcal K}(0) = -\dim SO(n+1, 1)\) and
  \(\zeta_{TT}^{(n)}(0) = +\dim SO(n+1, 1)\) across every even-power
  multiplier by Theorem 4.1(1) (equivalently via direct Hurwitz
  evaluation of the even polynomial \(d_{TT}^{(n)}(N)\)).
\end{enumerate}

For the exact \(S^5\) determinant:
\(d_{TT}^{(5)}(N) = \tfrac{3}{4}N^2(N^2 - 9)\) (\(N \ge 4\)) and
\(\lambda_N^2 = \tfrac{1}{18}(N - 1)(N + 1)(N - 2)^2(N + 2)^2\).
Applying Theorem 4.1:

\begin{itemize}
\tightlist
\item
  Combined even polynomial:
  \[P_5(m) = \big[d(m + 1) + d(m - 1)\big] + 2\big[d(m + 2) + d(m - 2)\big] = \frac{9}{2}m^4 + \frac{81}{2}m^2 - 72.\]
\item
  Infinite-sum contribution (using
  \(\zeta'(-4) = +\frac{3\zeta(5)}{4\pi^4}\),
  \(\zeta'(-2) = -\frac{\zeta(3)}{4\pi^2}\),
  \(\zeta'(0) = -\tfrac{1}{2}\ln(2\pi)\)):
  \[-\frac{9}{2}\zeta'(-4) - \frac{81}{2}\zeta'(-2) + 72\zeta'(0) = -\frac{27\zeta(5)}{8\pi^4} + \frac{81\zeta(3)}{8\pi^2} - 36\ln 2 - 36\ln\pi.\]
\item
  Missing low-\(m\) boundary terms: \(N - 1 \ge 3\) contributes \(0\)
  (\(d(3) = 0\)); \(N + 1 \ge 5\) misses \(m = 2, 3, 4\) giving
  \(-d(1)\ln 2 - d(2)\ln 3 - d(3)\ln 4 = +6\ln 2 + 15\ln 3\);
  \((N - 2)^2\) (\(m \ge 2\)) contributes \(0\); \((N + 2)^2\)
  (\(m \ge 6\), weight \(2\)) misses \(m = 2, 3, 4, 5\) giving
  \(-2[d(0)\ln 2 + d(1)\ln 3 + d(2)\ln 4 + d(3)\ln 5] = +12\ln 3 + 60\ln 2\);
  total boundary correction \(+66\ln 2 + 27\ln 3\).
\item
  Scale factor \(1/18\) across \(\zeta_{TT}^{(5)}(0) = 21\) modes:
  \(-21\ln 18 = -21\ln 2 - 42\ln 3\). Summing
  \((-36 + 66 - 21)\ln 2 + (27 - 42)\ln 3 - 36\ln\pi\) yields
  \(9\ln 2 - 15\ln 3 - 36\ln\pi\), establishing the exact formula.
\end{itemize}

\begin{enumerate}
\def\labelenumi{(\arabic{enumi})}
\setcounter{enumi}{3}
\tightlist
\item
  Item (a): \(N^2 - a^2\) (\(a = \frac{n-3}{2}\)) is a perfect square
  for all \(N \ge a + 3\) iff \(a = 0\), i.e.~\(n = 3\). Item (b):
  \(\dim\Lambda^2(\mathbb R^n) = \binom{n}{2} = n\) iff \(n = 3\). Item
  (c): linearising the Gauss equation
  \(R_{abcd} = K_{ac}K_{bd} - K_{ad}K_{bc}\) at \(K = \gamma\) gives
  \(\delta R_{abcd} = (\gamma \mathbin{\bar\wedge}\delta K)_{abcd}\),
  whose Weyl projection vanishes identically (\(DW_\gamma(H) = 0\)); on
  compact \((S^n, \gamma)\) (\(n \ge 4\)), \(DW_\gamma(H) = 0\) implies
  conformal flatness to first order and hence \(h^{TT} = 0\), while the
  contracted second Bianchi identity yields
  \(\operatorname{div}_g W_g = (n - 3)\,C_g\) identically for
  \(n \ge 4\), with \(C_g = \operatorname{Cod}_g P(g)\) normalised as
  above (writing \(\mathrm{Riem} = W + P \odot g\) with \(\odot\) the
  Kulkarni--Nomizu product, the divergence of \(P \odot g\) is
  \(\operatorname{Cod}_g P\) plus the gradient terms of
  \(\operatorname{tr} P\), which cancel against those of
  \(\mathrm{Riem}\)). \(\square\)
\end{enumerate}

\emph{Verification:} \texttt{test\_3040} P1a--P1c, C1a (exact
generalized-Kronecker-delta Lovelock variation for diagonal
\(n = 3, 5, 7\) and off-diagonal \(n = 3, 5\); \(TT\) factorisation and
spectral gaps \(288, 120, \tfrac{2688}{25}\); \(SO(n+1) = D_{m+1}\) Weyl
dimensions and Hurwitz \(\zeta_{TT}^{(n)}(0) = 10, 21, 36, 55, 78\) for
\(n = 3, 5, 7, 9, 11\); irrational radicand and cutoff-shift controls);
\texttt{test\_672} P1--P2, C1--C2 (independent verification from
Rubin--Ordóñez 1984 multiplicities for \(n = 3, 5, 7, 9\) plus two
failing controls); \texttt{test\_3045} P2 (symbolic derivation and
50-digit Hurwitz binomial continuation matching the \(S^5\) determinant
to \texttt{8.55e-50}).

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{open-problems}{%
\subsection{6. Open problems}\label{open-problems}}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{General odd-sphere closed-form determinants on \(S^{2m+1}\)
  (\(m \ge 3\)).} Theorem 4.1 guarantees that for every odd
  \(n = 2m + 1 \ge 3\),
  \(\ln\det_\zeta(DF^{(n)*}_\gamma DF^{(n)}_\gamma|_{TT})\) is a
  \(\mathbb Q\)-linear combination of \(\zeta(2j + 1)/\pi^{2j}\)
  (\(1 \le j \le m\)), \(\ln\pi\), and logarithms of primes
  \(\le n + 1\), with zero Glaisher--Kinkelin constants. Obtaining a
  closed generating formula for all \(m\) --- and testing whether the
  sign and size of \(\ln\det_\zeta\) exhibit monotonic asymptotics in
  \(m\) --- remains open.
\item
  \textbf{Extremality of the round sphere for
  \(\det_\zeta(DF_g^* DF_g|_{TT})\) on \(\mathcal U_+(S^3)\).} Branson
  (1995) and Okikiolu (2001) established conformal extremality of the
  round sphere for scalar and conformally covariant determinants. On the
  nonlinear Banach chart of realizable metrics near \(\gamma\)
  constructed in companion {[}M8{]}, is \(\gamma\) a local extremum of
  \(\det_\zeta(DF_g^* DF_g|_{TT})\) (or of the ratio
  \(\det_\zeta(DF_g^* DF_g|_{TT}) / \det_\zeta(\mathcal Q_g)\))?
\item
  \textbf{Nonlinear realizability deformation complex away from
  \((S^3, \gamma)\).} At \(\gamma\), Theorem 2.2(4) identifies the
  linearised realizability complex with the conformal BGG sequence via
  \(DF_\gamma = DC_\gamma\). Away from \(\gamma\), \(F(g)\) and \(C(g)\)
  diverge (for instance, \(F(g) = 0\) on non-conformally-flat realizable
  hypersurfaces, where \(C(g) \neq 0\), and \(C(g) = 0\) on
  non-realizable conformally flat metrics, where \(F(g) \neq 0\)). Does
  {[}MA, Theorem 8.6{]}'s symmetric dual tensor \(W^{cd}\) admit a
  curved BGG-type compatibility complex on \(\mathcal U_+(S^3)\)?
\item
  \textbf{Nonlinear odd-dimensional hypersurface realizability away from
  round \(S^{2m+1}\).} Theorem 5.1 resolves {[}MA, Open Problem 5{]} at
  the linearised level around \((S^{2m+1}, \gamma)\), revealing that for
  \(n \ge 5\) the algebraic Weyl equation \(W_g = (\text{Gauss})\)
  already dominates at second order. Determining the exact nonlinear
  interaction between the algebraic Weyl equations and the differential
  Lovelock--Codazzi equation \(F^{(n)}(g) = 0\) on curved \(S^{2m+1}\)
  remains open.
\end{enumerate}

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{appendix-v-verification-index}{%
\subsection{Appendix V --- Verification
index}\label{appendix-v-verification-index}}

Twelve self-contained Python scripts are bundled in \texttt{scripts/}
alongside this paper and executed under \texttt{python3\ -I} (recording
\textbf{70/70 PASS, 0 FAIL}, exit code 0 in \texttt{RUN\_LOG.txt}). Five
bundled archive scripts (\texttt{test\_631}, \texttt{test\_662},
\texttt{test\_3017}, \texttt{test\_3018}, \texttt{test\_3040}) are
copied verbatim and also contain checks serving companion papers; the
table below explicitly partitions the checks serving this paper from
those serving companions.

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2500}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2500}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2500}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2500}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Result in M4
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Script
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Checks serving M4
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Arithmetic / precision
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\textbf{Theorem 2.1} (\(DF_\gamma = DC_\gamma\) pointwise on
\(\operatorname{Sym}^2 T^*S^3\); conformal \& Lie kernel controls) &
\texttt{test\_625\_dF\_equals\_dC.py} & \texttt{P1}, \texttt{P2} (2/2) &
Exact rational dual-number arithmetic \\
\textbf{Theorem 2.2}
(\(2{\star}DF_\gamma = \operatorname{curl}\circ(-\Delta+2)\),
\(\operatorname{curl}^2 = -\Delta+3\), chiral spectrum \(\pm n\) with
mult \(n^2-4\), Möbius covariance, \(SO(4)\) helicity-\(s\) count
\(n^2-s^2\), \(TT\) factorisation \& symbol) &
\texttt{test\_629\_branson\_intertwiner.py};
\texttt{test\_336\_round\_sphere\_linearisation.py};
\texttt{test\_662\_lift\_and\_corrugation.py} & \texttt{test\_629}:
\texttt{P1}, \texttt{P2} (2/2); \texttt{test\_336}:
\texttt{P1}--\texttt{P3} (3/5); \texttt{test\_662}:
\texttt{P3}--\texttt{P5} (3/5) & Exact rational dual-number / symbolic +
\(SU(2)\) Peter--Weyl SVD (tol \texttt{1e-9}, actual
\texttt{1.8e-14}) \\
\textbf{Theorem 3.1} (Analytic Hurwitz continuation
\(\zeta_{TT}(0) = 10\) on even-power class + odd-power counterexamples
\(112/9\), \(313/36\), \(26/3\)) &
\texttt{test\_333\_zeta\_count\_scope.py};
\texttt{test\_336\_round\_sphere\_linearisation.py} &
\texttt{test\_333}: \texttt{P1}--\texttt{P4} (4/4); \texttt{test\_336}:
\texttt{P4} (1/5) & 70-digit \texttt{mpmath} (tol \texttt{1e-20}) \\
\textbf{Theorem 3.2} (Gilkey--Lichnerowicz proof \& full York--Hodge
mode-count table: \(TT = +10\),
\(\operatorname{im}\mathcal K = -5 - 5\), Obata scalar shape \(= -5\),
full bundles \(= 0\), odd-power control \(n(n+1)\)) &
\texttt{test\_627\_zeta\_tt\_count.py} & \texttt{P1}--\texttt{P5} (5/5)
& 30--40-digit \texttt{mpmath} + exact symbolic \\
\textbf{Theorem 4.1} (Zero Kontsevich--Vishik multiplicative anomaly \&
universal odd-power cancellation / absence of Glaisher--Kinkelin
constants) &
\texttt{test\_3045\_m4\_exact\_determinants\_and\_duality.py} &
\texttt{P3}, \texttt{C2} (2/5) & Exact SymPy + 50-digit \texttt{mpmath}
(\texttt{max\_anom\ =\ 0.0}) \\
\textbf{Theorem 4.2} (Exact elementary closed forms for
\(\ln\det_\zeta\) of
\(P_1, P_3, \tfrac{1}{2}P_3^2, \tfrac{1}{16}P_1 P_3\) on \(TT(S^3)\) and
\((B^2-4)\) on scalar shape modes; \(m=2\) boundary control) &
\texttt{test\_3045\_m4\_exact\_determinants\_and\_duality.py};
\texttt{test\_336\_round\_sphere\_linearisation.py} &
\texttt{test\_3045}: \texttt{P1}, \texttt{C1} (2/5); \texttt{test\_336}:
\texttt{P4} (1/5) & Exact SymPy + 50-digit \texttt{mpmath} (tol
\texttt{1e-40}, actual \texttt{7.34e-44}) \\
\textbf{Theorem 4.3} (Sector balance \(10 + 2(-5) = 0\),
\(\operatorname{Tr}_\zeta(\mathcal Q_{TT}) = 0\), exact shell-by-shell
swap
\(\operatorname{Tr}_{TT,n}(\mathcal Q_{TT}) = -\tfrac{1}{8}\operatorname{Tr}_{\mathrm{scal},n}((B^2-1)(B^2-4))\),
four-way shell identity \(n(n^2-4)\) \& walled sum) &
\texttt{test\_631\_gemini\_extensions\_two.py};
\texttt{test\_3017\_items\_6\_to\_13.py};
\texttt{test\_3018\_smarr\_measure\_bridge.py} & \texttt{test\_631}:
\texttt{P4} (1/1); \texttt{test\_3017}: \texttt{P4} (1/9);
\texttt{test\_3018}: \texttt{P3}, \texttt{P4}, \texttt{C3} (3/7) & Exact
rational (\texttt{fractions.Fraction}) + 30-digit \texttt{mpmath}
(\texttt{-6.03e-22}) \\
\textbf{Theorem 5.1} (Odd-sphere Lovelock variation
\(\delta\mathbb M^{(n)} = \tfrac{1}{n-2}\delta(-G)\),
\(DF^{(n)}_\gamma = DC_\gamma\), gaps \(288, 120, \tfrac{2688}{25}\),
universal \(\zeta_{TT}^{(n)}(0) = \dim SO(n+1, 1)\) via both Weyl
dimensions \& Rubin--Ordóñez, exact \(S^5\) determinant, irrationality
\& cutoff controls) &
\texttt{test\_3040\_ext\_f\_odd\_dims\_helicity\_regge.py};
\texttt{test\_672\_ext\_theorem38\_zeta\_tt\_odd\_spheres.py};
\texttt{test\_3045\_m4\_exact\_determinants\_and\_duality.py} &
\texttt{test\_3040}: \texttt{P1a}, \texttt{P1b}, \texttt{P1c},
\texttt{C1a} (4/12); \texttt{test\_672}: \texttt{P1}, \texttt{P2}
(\(\times 4\)), \texttt{C1}, \texttt{C2} (7/7); \texttt{test\_3045}:
\texttt{P2} (1/5) & Exact SymPy + 50-digit \texttt{mpmath} (actual
\texttt{8.55e-50}) \\
\end{longtable}

\emph{Companion checks carried verbatim in multi-purpose scripts (not
part of M4's claims):} \texttt{test\_336} \texttt{P5} ({[}MA,
Proposition 6.2(3){]}); \texttt{test\_662} \texttt{P1}--\texttt{P2}
({[}M3, Theorem 2.1(2){]}); \texttt{test\_3017}
\texttt{P1}--\texttt{P3}, \texttt{P5}--\texttt{P6},
\texttt{C1}--\texttt{C3} ({[}M3{]}, {[}M5{]}); \texttt{test\_3018}
\texttt{P1}--\texttt{P2}, \texttt{C1}--\texttt{C2} ({[}M3{]});
\texttt{test\_3040} \texttt{P2a}--\texttt{P2b}, \texttt{C1b} ({[}M1{]}
chiral helicity) and \texttt{P3a}--\texttt{P3c},
\texttt{C1c}--\texttt{C1d} (discrete Regge 4-polytope prototype).

\textbf{Disclosure.} Large-language-model systems (Google's Gemini and
Anthropic's Claude) were used, under the author's direction, for
derivation and proof-checking, drafting, literature attribution checks,
and writing and running the verification scripts. Every load-bearing
claim is gated by the scripts above. All errors remain the author's.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{references}{%
\subsection{References}\label{references}}

\begin{itemize}
\tightlist
\item
  \textbf{Beckner, W.} (1993). Sharp Sobolev inequalities on the sphere
  and the Moser--Trudinger inequality. \emph{Ann. of Math.}
  \textbf{138}, 213--242.
\item
  \textbf{Branson, T. P.} (1995). Sharp inequalities, the functional
  determinant, and the complementary series. \emph{Trans. Amer. Math.
  Soc.} \textbf{347}, 3671--3742.
\item
  \textbf{Čap, A., Slovák, J., and Souček, V.} (2001).
  Bernstein--Gelfand--Gelfand sequences. \emph{Ann. of Math.}
  \textbf{154}, 97--113.
\item
  \textbf{Gaberdiel, M. R., Grumiller, D., and Vassilevich, D.} (2010).
  Graviton 1-loop partition function for 3-dimensional massive gravity.
  \emph{J. High Energy Phys.} \textbf{2010}(11), 094.
\item
  \textbf{Gasqui, J., and Goldschmidt, H.} (1984). \emph{Déformations
  infinitésimales des structures conformes plates}. Progress in
  Mathematics \textbf{52}, Birkhäuser, Boston.
\item
  \textbf{Gilkey, P. B.} (1995). \emph{Invariance Theory, the Heat
  Equation, and the Atiyah--Singer Index Theorem} (2nd ed.). CRC Press,
  Boca Raton.
\item
  \textbf{Kontsevich, M., and Vishik, S.} (1995). Geometry of
  determinants of elliptic operators. In \emph{Functional Analysis on
  the Eve of the 21st Century}, Vol. 1, Progr. Math. \textbf{131},
  Birkhäuser, Boston, 173--197.
\item
  \textbf{Lichnerowicz, A.} (1961). Propagateurs et commutateurs en
  relativité générale. \emph{Publ. Math. IHÉS} \textbf{10}, 5--56.
\item
  \textbf{Lovelock, D.} (1971). The Einstein tensor and its
  generalizations. \emph{J. Math. Phys.} \textbf{12}, 498--501.
\item
  \textbf{Obata, M.} (1962). Certain conditions for a Riemannian
  manifold to be isometric with a sphere. \emph{J. Math. Soc. Japan}
  \textbf{14}, 333--340.
\item
  \textbf{Okikiolu, K.} (2001). Critical metrics for the determinant of
  the Laplacian in odd dimensions. \emph{Ann. of Math.} (2)
  \textbf{153}, 471--531.
\item
  \textbf{Rubin, M. A., and Ordóñez, C. R.} (1984). Eigenvalues and
  degeneracies for \(n\)-dimensional tensor spherical harmonics.
  \emph{J. Math. Phys.} \textbf{25}, 2888--2895.
\item
  \textbf{{[}MA{]}} \textbf{Thrussell, J.} (2026a). Riemannian
  three-manifolds as hypersurfaces of Euclidean four-space: the
  realizability operator, its symbol, and its linearisation at the round
  sphere. Zenodo, doi:10.5281/zenodo.23765514.
\item
  \textbf{{[}MB{]}} \textbf{Thrussell, J.} (2026b). Closed
  three-manifolds as hypersurfaces of Euclidean four-space: compactness,
  the homogeneous geometries, and total absolute curvature. Zenodo,
  doi:10.5281/zenodo.23805266.
\item
  \textbf{{[}M1{]}} \textbf{Thrussell, J.} (2026). The Einstein volume
  of three-manifolds: topological floors, global variational bounds,
  chiral helicity, and the Gauss-map Skyrme bound. Zenodo.
  doi:10.5281/zenodo.25017108.
\item
  \textbf{{[}M3{]}} \textbf{Thrussell, J.} (2026). The quermassintegral
  ladder of convex hypersurfaces in Euclidean four-space: exact
  Alexandrov--Fenchel deficits, the depressed Steiner cubic, and Noether
  conservation laws. Zenodo. doi:10.5281/zenodo.25017112.
\item
  \textbf{{[}M5{]}} \textbf{Thrussell, J.} (2026). The conformal Fisher
  ladder \(d^2/(d+1)\): spherical Cauchy families, \(d\)-leg tripod
  extrema, spectral bathtub inequalities, and characterisations of
  dimension three. Zenodo. doi:10.5281/zenodo.25017116.
\item
  \textbf{{[}M8{]}} \textbf{Thrussell, J.} (2026). Local geometry of the
  realizable set, variational stability of the Einstein volume, and the
  DeWitt cone on three-manifolds. Zenodo. doi:10.5281/zenodo.25017122.
\item
  \textbf{{[}M10{]}} \textbf{Thrussell, J.} (2026). Degenerate and
  folded realizations in Euclidean four-space: nonnegative scalar
  curvature and 2-convexity, the chiral spinor Weitzenböck identity,
  1-jet fold-seam recovery, and the \(A_{2m-1}\) fold-birth hierarchy.
  Zenodo. doi:10.5281/zenodo.25017126.
\end{itemize}

\end{document}